\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=160mm,textheight=248mm,centering,headsep=14pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={The Bourgain-Spencer expansion for elliptic equations in finite-range Gaussian media},pdfauthor={Yuanyang Hu},pdfsubject={Higher-order stochastic homogenization of the mean gradient}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\rd}{\R^d}
\newcommand{\cH}{\mathcal H}
\newcommand{\cL}{\mathcal L}
\newcommand{\cG}{\mathcal G}
\newcommand{\cB}{\mathcal B}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\wt}{\widetilde}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\one}{\mathbf 1}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Ran}{\operatorname{ran}}
\newcommand{\logp}{\log^{2d+1}}
\DeclareMathOperator*{\esssup}{ess\,sup}
\title[Higher-order homogenization of the mean gradient]{The Bourgain--Spencer expansion for elliptic equations\\ in finite-range Gaussian media}
\author{Yuanyang Hu}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup\centering\normalfont
  \vskip 12pt
  \normalsize\authors\par
  \vskip 4pt
  \small School of Mathematics and Statistics, Henan University\par
  475004 Kaifeng, China\par
  \endgroup}
\makeatother
\date{December 20, 2026}
\subjclass[2020]{Primary 35B27, 35J15. Secondary 60H25, 42B15}
\keywords{Stochastic homogenization, Bourgain--Spencer conjecture, annealed estimates, elliptic equations}
\begin{document}
\begin{abstract}
Let $d\ge2$ and $a=a_0(C_0*\xi)$, where $\xi$ is vector-valued white noise on $\rd$, $C_0$ is a smooth, compactly supported matrix kernel and $a_0$ is a $C_b^1$ map with symmetric, uniformly elliptic values. For a smooth, compactly supported vector field $f$, let $u_\eps$ solve $-\Div(a(\cdot/\eps)\nabla u_\eps)=\Div f$ in $\rd$ with $\nabla u_\eps\in L^2(\rd)$. For every fixed ellipticity ratio, the Bourgain--Spencer expansion of $\E\nabla u_\eps$ through order $2d-1$ contains only even powers of $\eps$. We determine $v_1,v_3,\ldots,v_{2d-1}$ up to additive constants by solving $d$ successive equations with the same constant-coefficient elliptic operator. The tensors in these equations depend only on the law of $a$. For $0<\eps\le1$ the $L^2(\rd)$ error in approximating $\E\nabla u_\eps$ by $\sum_{j=0}^{d-1}\eps^{2j}\nabla v_{2j+1}$ is at most a constant times $\eps^{2d}\logp(2/\eps)\norm f_{H^{2d}(\rd)}$.
\end{abstract}
\maketitle
\section{The expansion of the mean gradient}\label{sec:intro}

How accurately can one approximate the mean gradient in a random medium by solving constant-coefficient elliptic equations? Fix a dimension $d\ge2$ and let $\eps>0$ be the microscopic length. The Bourgain--Spencer conjecture, as stated by Duerinckx \cite[Conjecture~1]{D}, asks for $2d$ constant tensors such that, for every smooth, compactly supported forcing field and every $\eta>0$, the expansion of the mean gradient through order $2d-1$ has error $O(\eps^{2d-\eta})$ in $L^2(\rd)$ as $\eps\downarrow0$.\footnote{For references with a specified arXiv version, we use the numbering of that version.} We prove this estimate for symmetric, uniformly elliptic coefficients of the form $a_0(C_0*\xi)$, where $a_0$ is bounded with bounded continuous first derivatives, $C_0$ is smooth and compactly supported, and $\xi$ is Gaussian white noise.

Fix positive integers $r$ and $s$. On a probability space $(\Omega,\mathcal F,\mathbb P)$ let $\xi$ be standard $\R^r$-valued white noise on $\rd$. Write $\E$ for expectation. Thus $\xi$ is a centered Gaussian linear process with $\E[\xi(h)\xi(k)]=\int_{\rd}h\cdot k$ for $h,k\in L^2(\rd;\R^r)$. Fix $C_0\in C_c^\infty(\rd;\R^{s\times r})$ and $a_0\in C_b^1(\R^s;\R^{d\times d})$. Define
\begin{equation}
 G(x)=\int_{\rd}C_0(x-y)\,\xi(\mathrm dy),\qquad
 a(x)=a_0(G(x))\quad\text{for }x\in\rd .
 \label{eq:field}
\end{equation}
We assume that for some $\lambda\in(0,1]$,
\begin{equation}
 a_0(z)^t=a_0(z),\qquad \lambda I\le a_0(z)\le I\quad\text{for }z\in\R^s.
 \label{eq:ell}
\end{equation}
By the white noise isometry and the $L^2$ translation estimate applied entrywise, $\E|G(x)-G(y)|^2\le |x-y|^2\sum_{\alpha=1}^s\sum_{\beta=1}^r\norm{\nabla(C_0)_{\alpha\beta}}_{L^2}^2$. Gaussian moments give $\E|G(x)-G(y)|^{2d}=O(|x-y|^{2d})$ uniformly in $x,y$. Since $2d>d$, Kolmogorov's continuity theorem gives a continuous version of $G$, which we use throughout.

Write $B_t(x)$ for the open ball of radius $t>0$ about $x$ and set $\rho=1+\sup(\{|z|:C_0(z)\ne0\}\cup\{0\})$. For a measurable $U\subset\rd$, let $\mathcal F_\xi(U)$ be generated by all $\mathbb P$-null events in $\mathcal F$ and by the variables $\xi(h)$ with $h\in L^2(\rd;\R^r)$ vanishing almost everywhere outside $U$. Disjoint sets give orthogonal, hence independent, Gaussian families. Adjoining null events preserves independence. The field $a$ is stationary by translation invariance of the law of $\xi$ and jointly measurable by path continuity. Since $\supp C_0(x-\cdot)\subset B_\rho(x)$ and \eqref{eq:field} holds almost surely at each $x$, $a(x)$ is $\mathcal F_\xi(B_\rho(x))$-measurable. Hence $\sigma(a|_E):=\sigma\{a(x):x\in E\}\subset\mathcal F_\xi(\bigcup_{x\in E}B_\rho(x))$ for $E\subset\rd$. In particular, $\sigma(a|_E)$ and $\sigma(a|_F)$ are independent if $\operatorname{dist}(E,F)>2\rho$.

Write $\norm{\cdot}_p$ for the $L^p(\rd)$ norm. Let $\dot H^1(\rd)$ be the completion of $C_c^\infty(\rd)$ in the norm $\varphi\mapsto\norm{\nabla\varphi}_2$, with representatives identified up to additive constants. For $f\in C_c^\infty(\rd;\R^d)$ and $0<\eps\le1$, let $u_\eps\in\dot H^1(\rd)$ solve
\begin{equation}
 -\Div(a(\cdot/\eps)\nabla u_\eps)=\Div f\quad\text{in }\rd .
 \label{eq:pde}
\end{equation}
In weak form, \eqref{eq:pde} reads $\int_{\rd}\nabla\varphi\cdot(a(\cdot/\eps)\nabla u_\eps+f)=0$ for every $\varphi\in\dot H^1(\rd)$. By \eqref{eq:ell} and the Lax--Milgram theorem, $u_\eps$ exists uniquely in $\dot H^1(\rd)$. Testing with $u_\eps$ gives $\norm{\nabla u_\eps}_2\le\lambda^{-1}\norm f_2$ almost surely.

Let $A_1$ be a real $d\times d$ matrix. For each $j\ge2$ let $A_j:(\rd)^{j-1}\to\R^{d\times d}$ be multilinear and symmetric in its $j-1$ arguments. With $e_1,\ldots,e_d$ the standard basis of $\rd$, we set, for every $v:\rd\to\rd$ with weak derivatives of order $j-1$,
\begin{equation}
 A_j\nabla^{j-1}v
 =\sum_{i_1,\ldots,i_{j-1}=1}^d
 A_j[e_{i_1},\ldots,e_{i_{j-1}}]\,
 \partial_{i_1}\cdots\partial_{i_{j-1}}v\quad\text{for }j\ge2 .
 \label{eq:tensor}
\end{equation}
Given $A_1,\ldots,A_{2d}$ with $A_1$ symmetric positive definite, put $\cL=-\Div A_1\nabla$. Applying \eqref{eq:tensor} to the gradients in the recursion of \cite[(2.2)--(2.3)]{DGL} and \cite[Definition~3.3]{D}, we define the scalar functions $v_1,\ldots,v_{2d}\in\dot H^1(\rd)$ by
\begin{equation}
 \begin{aligned}
 \cL v_1&=\Div f &&\text{in }\rd,\\
 \cL v_n&=\Div\sum_{j=2}^n A_j\nabla^{j-1}\nabla v_{n+1-j}
 &&\text{in }\rd\text{ for }2\le n\le 2d .
 \end{aligned}
 \label{eq:hierarchy}
\end{equation}
For integrable $h$ we use $\widehat h(p)=\int_{\rd}e^{-\ii p\cdot x}h(x)\dd x$ and extend the transform to $L^2$ by density. For $k\ge0$ let $H^k(\rd)$ consist of the $L^2$ fields with finite norm $\norm h_{H^k}=(2\pi)^{-d/2}\norm{(1+|p|^2)^{k/2}\widehat h}_2$. For $p\ne0$ the symbol $-p\otimes p/(p^tA_1p)$ of $\nabla\cL^{-1}\Div$ has norm at most the reciprocal of the least eigenvalue of $A_1$. Thus $\nabla v_1\in H^k$ for every $k\ge0$ since $f\in C_c^\infty$. For $2\le j\le n$, $\nabla v_{n+1-j}\in H^{k+j-1}$ implies $A_j\nabla^{j-1}\nabla v_{n+1-j}\in H^k$. By induction, \eqref{eq:hierarchy} determines each $v_n$ uniquely in $\dot H^1(\rd)$ with $\nabla v_n\in H^k$ for all $k\ge0$.

Unless otherwise specified, $C_1,C_2,\ldots$ and $c_1,c_2,\ldots$ are positive constants depending only on $d,\lambda,C_0$ and $a_0$. Write $\mathbb N_0=\{0,1,2,\ldots\}$. We use $|\cdot|$ for the Euclidean norm of real or complex vectors and the induced matrix norm.

\begin{theorem}\label{th:main}
Assume \eqref{eq:field} and \eqref{eq:ell}. There are tensors $A_1,\ldots,A_{2d}$ depending only on the law of $a$, with $A_1$ symmetric and $\lambda I\le A_1\le I$, such that for every $f\in C_c^\infty(\rd;\R^d)$ and $0<\eps\le1$, the solutions $u_\eps$ of \eqref{eq:pde} and $v_1,\ldots,v_{2d}$ of \eqref{eq:hierarchy} satisfy
\begin{equation}
 \left\|\E\nabla u_\eps-\sum_{n=1}^{2d}\eps^{n-1}\nabla v_n\right\|_2
 \le C_1\eps^{2d}\logp(2/\eps)\norm{f}_{H^{2d}(\rd)}.
 \label{eq:main}
\end{equation}
In particular, for each $0<\eta<1$ the error is at most
$C_2(\eta)\eps^{2d-\eta}\norm{f}_{H^{2d}(\rd)}$. Moreover, $\nabla v_{2j}=0$ for $1\le j\le d$.
\end{theorem}

Since $\eps^\eta\logp(2/\eps)\to0$ as $\eps\downarrow0$ for every $\eta>0$, \eqref{eq:main} gives the conjectured rate under \eqref{eq:field}--\eqref{eq:ell} for each fixed $\lambda\in(0,1]$. Only the equations with $n=1,3,\ldots,2d-1$ in \eqref{eq:hierarchy} are needed. Indeed, $\nabla v_{2j}=0$ for $1\le j\le d$, and for odd $n$ the term with $A_j$ vanishes for even $j$ because $n+1-j$ is even.

Conlon and Naddaf studied homogenization on the lattice \cite{CN} and regularity of averaged Green's functions for differential and difference equations \cite{CNG}. For small i.i.d. scalar perturbations of the identity on $\Z^d$, $d\ge3$, Bourgain \cite{B} estimated the convolution kernel between the discrete divergence and gradient in the averaged operator. For $0<\eta<1$ and perturbations sufficiently small in terms of $d,\eta$, Kim and Lemm \cite{KL} improved the decay in the separation $R$ from $O(R^{-2d+\eta})$ to $O(R^{-3d+\eta})$ as $R\to\infty$. Keller and Lemm \cite{KeL} used the kernel bounds to expand the averaged Green's function and its derivatives at large distances. Conlon and Dabkowski \cite{CD} estimated second differences of the averaged Green function on $\Z^d$. For small independent perturbations on the lattice, Bhagwati and Lemm \cite{BL} obtained the sharp decay rate $R^{-3d}$ for the kernel of the effective operator.

For continuum equations, Duerinckx, Gloria and Lemm \cite[Conjecture~1.3 and Proposition~2.1]{DGL} related higher-order homogenization to the expansion at zero of the Fourier multiplier in the averaged equation. Under the Gaussian assumptions of \cite[Theorem~2]{D}, let $v_1,\ldots,v_d$ solve \eqref{eq:hierarchy} for $1\le n\le d$ with the tensors specified in \cite[Theorem~2]{D} and put $h=\E\nabla u_\eps-\sum_{n=1}^d\eps^{n-1}\nabla v_n$. For sufficiently small $\eta>0$ and $p>d/\eta$, Duerinckx bounded the $L^p(\rd)$ norm of $x\mapsto(|B_\eps(x)|^{-1}\int_{B_\eps(x)}|h(y)|^2\dd y)^{1/2}$ by $O(\eps^{d-\eta})$.

Duerinckx, Lemm and Pagano \cite[Theorems~3.1--3.2]{DLP} studied perturbations of a constant matrix $A_{\rm ref}$. Their Corollary~3.6(i) applies under the stretched exponential $\alpha$-mixing hypothesis of their Theorem~3.1 and the bound $\delta:=\norm{a-A_{\rm ref}}_{L^\infty(\rd\times\Omega)}\le1/C_3$, where $C_3$ depends only on $d$ and the mixing parameters. For smooth, compactly supported $f$, their approximation of $\E\nabla u_\eps$ with $\ell$ tensors has $L^2$ error $O(\eps^{\ell-\eta})$ whenever $\ell\ge1$ is an integer, $0\le\eta<1$ and $\ell-\eta<2d-C_3\delta$.

Our proof uses cancellation in products of two or three centered random variables. If two or three bounded, centered variables split into two independent nonempty groups, one group is a singleton and the product has mean zero. Four factors can form two pairs. For independent, bounded, centered real variables $X_1,X_2$ of positive variance, $\E[X_1X_2X_1X_2]=\E[X_1^2]\E[X_2^2]>0$. Each site in the path $(x,y,x,y)$ of \cite[Remark~3.3]{DLP} likewise occurs twice.

For a length $L\ge1$, let $T$ be the Fourier multiplier with symbol
\[
 T(p)=\big(1-(1+L^2|p|^2)^{-2(d+3)}\big)\frac{p\otimes p}{|p|^2}
 \quad\text{for }p\ne0 .
\]
Since $b=I-a$ satisfies $\norm{Tb}_{L^2\to L^2}\le1-\lambda$, the series $D=\sum_{n\ge0}b(Tb)^n$ converges in operator norm. Set $W=D-\E D$, where $(\E D)g=\E[Dg]$ for deterministic $g\in L^2(\rd;\C^d)$. For any bounded deterministic Fourier multiplier $H$, consider $\E[WHW]$ and $\E[WHWHW]$ as maps from $L^2(F;\C^d)$ to $L^2(E;\C^d)$ by zero extension and restriction. Here $E,F\subset\rd$ are measurable and $\ell=\operatorname{dist}(E,F)>8\rho$. We truncate the outer factors $W$ and split the middle $W$ in the cubic term into two truncated parts. Each truncated product has mean zero since one centered factor is independent of the others. The truncation errors bound the restricted operator norms by $O(e^{-c_2\ell/L}\norm H_{L^2\to L^2})$ and $O(e^{-c_2\ell/L}\norm H_{L^2\to L^2}^2)$, respectively.\par After extracting the terms with at most three centered factors, we express the remainder as a nonnegative quadratic form. For a deterministic field $g$ with $\widehat g$ supported in $|p|\le 1/L$, we bound this form by a constant times $L^{-2d}\norm g_2^2$. The proof uses two estimates for the same centered operator, first on a deterministic input and then on a random input. We recover the tensors in \eqref{eq:hierarchy} by comparing the resulting approximations to the averaged symbol at scales $L$ and $2L$.

\section{The equation for the mean and a resolvent identity}\label{sec:res}
Equip $\cH=L^2(\rd;\C^d)$ and $\cG=L^2(\Omega;\cH)$ with inner products conjugate linear in the first variable. Identify each $g\in\cH$ with the constant random field $\omega\mapsto g$. The orthogonal projections $P,Q$ on $\cG$ onto this copy of $\cH$ and its orthogonal complement are given by $Ph=\E h$ and $Qh=h-Ph$, respectively. Write $\norm{\cdot}_{\op}$ for the operator norm.

Let $V(\omega)$ be linear on $\cH$ with $\sup_{\omega\in\Omega}\norm{V(\omega)}_{\op}<\infty$. For each $g\in\cH$ assume $\omega\mapsto V(\omega)g$ is strongly measurable and set $(\E V)g=\E[Vg]$. For $h\in\cG$ write
\[
 (Vh)(\omega)=V(\omega)h(\omega),\qquad
 ((\E V)h)(\omega)=(\E V)(h(\omega))
 \quad\text{for a.e. }\omega\in\Omega .
\]
Approximation by simple functions and the bound on $V$ give $Vh\in\cG$. As $Ph$ is deterministic, $PVPh=\E[V(Ph)]=(\E V)Ph=P((\E V)h)$, so $\E V$ commutes with $P,Q$.

Let $K$ project $\cH$ orthogonally onto $\{\nabla v:v\in\dot H^1(\rd;\C)\}$. By density of $C_c^\infty$ in $\dot H^1$, $h\in\ker K$ if and only if $\Div h=0$ in distributions, or equivalently $p^t\widehat h(p)=0$ a.e. Hence
\[
 K(p)=n(p)\otimes n(p),\qquad n(p)=p/|p|\quad\text{for }p\in\rd\setminus\{0\}.
\]
We write $K(p)$ for the symbol of $K$, and similarly for other multipliers. Set $K(0)=0$. Symbol identities hold a.e. On $\cG$, $K$ acts on each realization and commutes with $P$, so $KQ=QK$ is an orthogonal projection.

Let $b$ act by multiplication by $I-a(x)$ on each realization. By \eqref{eq:ell}, $0\le b\le qI$ with $q=1-\lambda$. With the inverse taken on $\cG$, define on $\cH=\Ran P$
\begin{equation}
 \cA=P b(I-KQb)^{-1}P,\qquad \cB=I-\cA .
 \label{eq:eff}
\end{equation}
The Neumann series in \eqref{eq:eff} converges in operator norm since $\norm{KQb}_{\op}\le q<1$. For $j\ge0$, expanding $Q=I-P$ in $Pb(KQb)^jP$ on $\cH$ gives a finite signed sum of products of $\E[b(Kb)^i]$, $0\le i\le j$, with $K$ between successive factors. For $y\in\rd$ put $(\tau_y g)(x)=g(x-y)$. Conjugation by $\tau_y$ fixes $K$ and replaces $b$ by $b(\cdot-y)$. By stationarity, each expectation commutes with $\tau_y$, so $\cA,\cB$ are Fourier multipliers. To derive the equation for the mean from \eqref{eq:eff}, we use the Schur complement method attributed to Conlon, Naddaf and Sigal in \cite[Section~2.2 and Lemma~2.1]{DLP}.

\begin{lemma}\label{lem:mean}
The operator $\cB$ in \eqref{eq:eff} is self-adjoint and satisfies $\lambda I\le\cB\le I$. For each $0<\eps\le1$, the solution $u_\eps$ of \eqref{eq:pde} satisfies
\begin{equation}
 K(p)\cB(\eps p)\widehat{\E\nabla u_\eps}(p)
 =-K(p)\widehat f(p)\quad\text{for almost every }p\in\rd .
 \label{eq:mean}
\end{equation}
\end{lemma}
\begin{proof}
For $g\in\cH$ put $w_g=(I-KQb)^{-1}g-g$. Then $w_g=KQb(g+w_g)\in\Ran(KQ)$. Since $a=I-b$ and $Qg=0$, we have $KQa(g+w_g)=w_g-KQb(g+w_g)=0$. Also, $Pw_g=0$, so $Pa(g+w_g)=g-\cA g=\cB g$ by \eqref{eq:eff}. Thus $w_{g'}\perp a(g+w_g)$ for every $g'\in\cH$, and
\[
 \ip{g'}{\cB g}_{\cH}=\ip{g'+w_{g'}}{a(g+w_g)}_{\cG}
 \quad\text{for }g,g'\in\cH .
\]
Since $a=a^t$ is real, $\cB$ is self-adjoint. For $z\in\Ran(KQ)$, write $g+z=(g+w_g)+(z-w_g)$. The cross term vanishes since $z-w_g\in\Ran(KQ)$ and $KQa(g+w_g)=0$. Hence $\ip{g+z}{a(g+z)}_{\cG}-\ip{g}{\cB g}_{\cH}=\ip{z-w_g}{a(z-w_g)}_{\cG}\ge0$, with equality at $z=w_g$. Thus
\begin{equation}
 \ip{g}{\cB g}_{\cH}
 =\min_{z\in\Ran(KQ)}\ip{g+z}{a(g+z)}_{\cG}
 \quad\text{for }g\in\cH .
 \label{eq:min}
\end{equation}
For $z\in\Ran(KQ)$ we have $Pz=0$, so $\norm{g+z}_{\cG}^2=\norm g_{\cH}^2+\norm z_{\cG}^2$. By \eqref{eq:ell}, the minimum in \eqref{eq:min} is at least $\lambda\norm g_{\cH}^2$ and, by taking $z=0$, at most $\norm g_{\cH}^2$.

Put $b_\eps=b(\cdot/\eps)$. For each realization, \eqref{eq:pde} gives $K(a(\cdot/\eps)\nabla u_\eps+f)=0$ in $\cH$. Since $K\nabla u_\eps=\nabla u_\eps$ and $\norm{Kb_\eps}_{\op}\le q<1$, we have $\nabla u_\eps=-(I-Kb_\eps)^{-1}Kf$. For deterministic $h\in\cH$, joint measurability of $b_\eps$ and separability of $\cH$ give strong measurability of $b_\eps h$. Approximation by simple random fields and $\norm{b_\eps}_{\op}\le q$ extend this assertion to $h\in\cG$. Hence every $(Kb_\eps)^jKf$ is strongly measurable. As $\norm{(Kb_\eps)^jKf}_{\cH}\le q^j\norm f_2$, $\sum_{j\ge0}(Kb_\eps)^jKf$ converges to $-\nabla u_\eps$ in $\cG$. For $\eps=1$ put $g=P\nabla u_1$, $w=Q\nabla u_1$. Applying $Q$ to $K(a\nabla u_1+f)=0$ gives $w=KQb(g+w)$ since $Qf=0$. Thus $w=w_g$. Applying $P$ gives $K(Pa(g+w_g)+f)=K(\cB g+f)=0$.

For $0<\eps\le1$, the unitary dilation $(J_\eps h)(x)=\eps^{-d/2}h(x/\eps)$ acts only in space and commutes with $P,Q$. It commutes with $K$ since $K(\eps p)=K(p)$. As $b_\eps=J_\eps bJ_\eps^{-1}$, \eqref{eq:eff} gives $I-Pb_\eps(I-KQb_\eps)^{-1}P=J_\eps\cB J_\eps^{-1}$ on $\cH$. Applying $Q$ and $P$ as for $\eps=1$ yields $K(J_\eps\cB J_\eps^{-1}P\nabla u_\eps+f)=0$. Now $\widehat{J_\eps h}(p)=\eps^{d/2}\widehat h(\eps p)$, so $J_\eps\cB J_\eps^{-1}$ has symbol $\cB(\eps p)$, proving \eqref{eq:mean}.
\end{proof}

Fix $L\ge1$, put $m=d+3$ and omit the subscript $L$ on the operators below. With $T$ as in the introduction, we split $K=T+N$ and define $S$ componentwise on $\cH$ and $X$ on $\cG$ by
\begin{equation}
 S(p)=(1+L^2|p|^2)^{-m}\quad\text{for }p\in\rd,\qquad
 T=K(I-S^2),\quad N=KS^2,\quad X=KSQ .
 \label{eq:split}
\end{equation}
Since $K,S,Q$ commute and $0<S(p)\le1$, $T,N,X$ are self-adjoint contractions. As $X^2=NQ$, we have $KQ=T-TP+X^2$. Since $\norm{Tb}_{\op}\le q<1$, the series for $D$ sums to
\begin{equation}
 D=b(I-Tb)^{-1},\qquad M=\E D,\qquad W=D-M .
 \label{eq:D}
\end{equation}
As $\tau_yT=T\tau_y$, we have $\tau_yD\tau_y^{-1}=b(\cdot-y)(I-Tb(\cdot-y))^{-1}$. By stationarity, $\tau_yM\tau_y^{-1}=M$, so $M$ is a Fourier multiplier. Since $\E[Wg]=0$ for $g\in\cH$, $PWP=0$ on $\cG$.

\begin{lemma}\label{lem:order}
On $\cH$, for every realization,
\begin{equation}
 0\le D\le q(I-qT)^{-1},\qquad
 0\le KS D SK\le q I.
 \label{eq:order}
\end{equation}
Both inequalities hold with $D$ replaced by $M$.
\end{lemma}
\begin{proof}
For $0\le e\le qI$ on $\cH$, $\norm{Te}_{\op}\le q<1$, so $D(e)=e(I-Te)^{-1}=(I-eT)^{-1}e$ is self-adjoint. Let $t\mapsto e(t)$ be differentiable in operator norm on $[0,1]$ with $0\le e(t)\le qI$ and $e'(t)\ge0$. Since $(I-e(t)T)^{-1}=((I-Te(t))^{-1})^*$, differentiation gives
\[
 \frac{\mathrm d}{\mathrm dt}D(e(t))
 =(I-e(t)T)^{-1}e'(t)(I-Te(t))^{-1}\ge0\quad\text{for }0<t<1.
\]
Integrating along $e(t)=tb$ and $e(t)=b+t(qI-b)$ from $0$ to $1$ gives $0\le D\le q(I-qT)^{-1}$. Hence $0\le KS D SK\le KS\,q(I-qT)^{-1}SK$ since $KS=(SK)^*$. By $T(p)K(p)=(1-S(p)^2)K(p)$, the symbol of $KS\,q(I-qT)^{-1}SK$ is
\[
 \frac{qS(p)^2}{1-q+qS(p)^2}K(p)\le qI\quad\text{for }p\ne0.
\]
Indeed, $1-q+qS(p)^2-S(p)^2=(1-q)(1-S(p)^2)\ge0$. Taking expectations proves \eqref{eq:order} for $M$.
\end{proof}

For $B\in\{D,M\}$, $XBX=Q(KS B SK)Q$. Applying Lemma~\ref{lem:order} to $(Qh)(\omega)$ and integrating gives $0\le\ip{h}{XBXh}_{\cG}\le q\norm{Qh}_{\cG}^2$ for $h\in\cG$. Thus $I-XBX\ge\lambda I$ on $\cG$. Put
\begin{equation}
 R=(I-XDX)^{-1},\qquad R_0=(I-XMX)^{-1}.
 \label{eq:R}
\end{equation}
In particular, $I\le R,R_0\le\lambda^{-1}I$. Define the deterministic multipliers $U,H$ by
\begin{equation}
 U(p)=\frac{K(p)}{1-S(p)^2 n(p)^t M(p)n(p)}\quad\text{for }p\ne0,
 \qquad H=SUS .
 \label{eq:H}
\end{equation}
Set $U(0)=0$. By \eqref{eq:order}, the symbol of $KSMSK$ in the direction $n(p)$ satisfies $0\le S(p)^2n(p)^tM(p)n(p)\le q$ a.e. Thus the denominator in \eqref{eq:H} is at least $\lambda$. On $\Ran Q$, $X=KS$ and $X(XMX)^jX$ has symbol
\[
 S(p)^2K(p)\big(S(p)^2n(p)^tM(p)n(p)\big)^j
 \quad\text{for a.e. }p\ne0,\quad j\ge0 ,
\]
by $K(p)M(p)K(p)=(n(p)^tM(p)n(p))K(p)$. Since $0\le S(p)^2n(p)^tM(p)n(p)\le q<1$ almost everywhere, summing over $j$ in operator norm gives $XR_0X=H$ on $\Ran Q$. Since $XP=0$, $XR_0X$ vanishes on $\Ran P$. Thus $XR_0X=QH$ on $\cG$. On $\cH$ define
\begin{equation}
 \cC=P(D+DXRXD)P,\qquad
 \wt\cC=M+\E[WHW]+\E[WHWHW].
 \label{eq:cap}
\end{equation}
As $\norm{XDX}_{\op}\le q<1$, $R=\sum_{j\ge0}(XDX)^j$ in operator norm. In $PDX(XDX)^jXDP$ expand $X=KS(I-P)$. As in the expansion following \eqref{eq:eff}, apply $PVP=(\E V)P$ to each product $V$ between successive projections $P$. Conjugation by $\tau_y$ fixes $KS,M,H$ and replaces $b$ by $b(\cdot-y)$ in $D$ and $W=D-M$. By stationarity, $\cC$ and $\wt\cC$ in \eqref{eq:cap} commute with translations and hence are Fourier multipliers.

Reversing the order of the self-adjoint factors in $DXRXD$, $WHW$ and $WHWHW$ leaves each product unchanged. Since $P=P^*$ and expectation commutes with adjoints, $\cC$ and $\wt\cC$ in \eqref{eq:cap} are self-adjoint. By \eqref{eq:order} and \eqref{eq:H}, $\norm D_{\op}\le q/\lambda$, $\norm W_{\op}\le 2q/\lambda$ and $\norm H_{\op}\le1/\lambda$. Together with $\norm R_{\op}\le1/\lambda$ these bounds give $\norm{\cC}_{\op}+\norm{\wt\cC}_{\op}\le C_4$ uniformly in $L$.

\begin{lemma}\label{lem:square}
Let $\cA$, $\cC$ and $\wt\cC$ be given by \eqref{eq:eff} and \eqref{eq:cap}. Then
\begin{equation}
 \cA=\cC(I-T\cA),\qquad
 \ip{g}{(\cC-\wt\cC)g}_{\cH}=\ip{XWQHWg}{R XWQHWg}_{\cG}
 \quad\text{for }g\in\cH .
 \label{eq:square}
\end{equation}
\end{lemma}
\begin{proof}
For $g\in\cH$ let $h=b(I-KQb)^{-1}g$. Then $Ph=\cA g$ and $h=b(g+KQh)$. By $KQ=T-TP+X^2$, $(I-bT)h=b(g-T\cA g+X^2h)$. As $(I-bT)^{-1}b=D$, left multiplication by $X(I-bT)^{-1}$ gives $(I-XDX)Xh=XD(g-T\cA g)$. Hence by \eqref{eq:R},
\[
 h=D(g-T\cA g)+DX^2h,\qquad Xh=RXD(g-T\cA g).
\]
Substitute $Xh=RXD(g-T\cA g)$ into the equation for $h$ and apply $P$. Since $g-T\cA g$ is deterministic, $P(g-T\cA g)=g-T\cA g$. Thus $\cA g=P(D+DXRXD)P(g-T\cA g)=\cC(I-T\cA)g$.

On $\cH$, $PDP=M$. Since $MP=PM$ and $XP=PX=0$, we have $XMP=PMX=0$, so $\cC=M+PWXRXWP$. Set $V=XWX$ on $\cG$. By \eqref{eq:D} and \eqref{eq:R}, $V=R_0^{-1}-R^{-1}$, whence $R-R_0=R_0VR=RVR_0$. Substituting $R=R_0+RVR_0$ in $R_0VR$ gives
\begin{equation}
 R=R_0+R_0 V R_0+R_0 V R V R_0 .
 \label{eq:exact}
\end{equation}
By $PWP=0$, $PWQ=PW$ and $QHWP=HQWP=HWP$. Substituting the first two terms of \eqref{eq:exact} for $R$ in $PWXRXWP$ and using $XR_0X=QH$ and $V=XWX$ gives, respectively,
\[
 PWQHWP=PWHWP,\qquad
 PWQHWQHWP=PWHWHWP .
\]
On $\cH$ the right sides equal $\E[WHW]$ and $\E[WHWHW]$. For the last term of \eqref{eq:exact}, set $Y=VR_0XWP:\cH\to\cG$. Since $Y^*=PWXR_0V$, we have $\cC-\wt\cC=PWXR_0VRVR_0XWP=Y^*RY$. Now $Yg=XW(XR_0X)Wg=XWQHWg$ for $g\in\cH$, proving \eqref{eq:square}.
\end{proof}

By \eqref{eq:square} and $I\le R\le\lambda^{-1}I$, the remainder $\mathcal E_L=\cC-\wt\cC$ satisfies $0\le\ip{g}{\mathcal E_Lg}_{\cH}\le\lambda^{-1}\norm{XWQHWg}_{\cG}^2$ for every $g\in\cH$. To bound $\ip{g}{\mathcal E_L g}_{\cH}$ by a constant times $L^{-2d}\norm g_{\cH}^2$, it therefore suffices to bound $\norm{XWQHWg}_{\cG}$ by a constant times $L^{-d}\norm g_{\cH}$.

\section{Exponential decay between separated sets}\label{sec:local}

For measurable $E\subset\rd$, let $\one_E$ denote multiplication by its indicator. Set $d_E(z)=\operatorname{dist}(z,E)$ and $E_t=\{z:d_E(z)<t\}$ for $t>0$, with $\inf\varnothing=\infty$. Spatial operator norms are on $\cH$.

\begin{lemma}\label{lem:weight}
There are $c_1>0$ and $C_5<\infty$ such that for every $L\ge1$, every bounded real Lipschitz function $\phi$ with $\norm{\nabla\phi}_\infty\le c_1/L$ and any matrix multiplication operator $0\le e\le qI$ on $\cH$,
\begin{equation}
 \norm{\mathrm e^\phi(I-Te)^{-1}\mathrm e^{-\phi}}_{\op}
 +\norm{\mathrm e^\phi(I-eT)^{-1}\mathrm e^{-\phi}}_{\op}\le C_5 .
 \label{eq:weight}
\end{equation}
\end{lemma}
\begin{proof}
Write $T_L$ for $T$ in \eqref{eq:split}. The unitary dilation $(J_Lh)(x)=L^{-d/2}h(x/L)$ gives $J_L^{-1}T_LJ_L=T_1$ and $J_L^{-1}AJ_L=A(L\,\cdot)$ for $A\in\{\phi,e\}$. Since $\norm{\nabla[\phi(L\,\cdot)]}_\infty\le c_1$ and $0\le e(L\,\cdot)\le qI$, it suffices to prove \eqref{eq:weight} at $L=1$. In the rest of this proof $T=T_1$ and the subscript $\delta$ denotes a cutoff in the heat integral. Then
\begin{equation}
 T(p)=p\otimes p\sum_{j=1}^{2m}(1+|p|^2)^{-j}\quad\text{for }p\in\rd .
 \label{eq:Tformula}
\end{equation}
Write $p_t(z)=(4\pi t)^{-d/2}\exp(-|z|^2/(4t))$ for $z\in\rd$ and $t>0$. For $0<\delta<1$ let $T_\delta$ be convolution with the matrix kernel
\[
 -\sum_{j=1}^{2m}\frac1{(j-1)!}
 \int_\delta^{1/\delta} e^{-t}t^{j-1}\nabla^2p_t(z)\dd t
 \quad\text{for }z\in\rd .
\]
As $\delta\downarrow0$, $\int_\delta^{1/\delta}e^{-(1+|p|^2)t}t^{j-1}\dd t\uparrow (j-1)!(1+|p|^2)^{-j}$. Since $\widehat{-\nabla^2p_t}(p)=(p\otimes p)e^{-t|p|^2}$, \eqref{eq:Tformula} gives $0\le T_\delta(p)\uparrow T(p)\le I$. Thus $|(T(p)-T_\delta(p))\widehat g(p)|\le|\widehat g(p)|$, and dominated convergence gives $T_\delta g\to Tg$ in $\cH$ for $g\in\cH$.

Let $\theta=\norm{\nabla\phi}_\infty$. For $z=x-y$, the difference $\mathrm e^\phi T_\delta\mathrm e^{-\phi}-T_\delta$ has kernel $\big(\mathrm e^{\phi(x)-\phi(y)}-1\big)$ times the kernel of $T_\delta$ at $z$, with $|\mathrm e^{\phi(x)-\phi(y)}-1|\le\theta|z|\mathrm e^{\theta|z|}$. Since $\nabla^2p_t(z)=(z\otimes z/(4t^2)-I/(2t))p_t(z)$ and $\theta|z|\le |z|^2/(8t)+2\theta^2t$, setting $z=\sqrt t\,w$ gives
\[
 \int_{\rd}|z|e^{\theta|z|}|\nabla^2p_t(z)|\dd z
 \le C_6 t^{-1/2} e^{C_6\theta^2 t}\quad\text{for }t>0 .
\]
The matrix norm of the kernel of $\mathrm e^\phi T_\delta\mathrm e^{-\phi}-T_\delta$ at $(x,y)$ is at most $k_\delta(x-y)$, where
\[
 k_\delta(z)=\theta |z|\mathrm e^{\theta|z|}
 \sum_{j=1}^{2m}\frac{1}{(j-1)!}
 \int_\delta^{1/\delta} e^{-t}t^{j-1}|\nabla^2p_t(z)|\dd t
 \quad\text{for }z\in\rd .
\]
If $C_6\theta^2\le1/2$, Tonelli's theorem and $e^{-t+C_6\theta^2t}\le e^{-t/2}$ give, uniformly in $\delta$,
\[
 \norm{k_\delta}_1\le C_6\theta\sum_{j=1}^{2m}\frac1{(j-1)!}
 \int_0^\infty t^{j-3/2}e^{-t/2}\dd t\le C_7\theta .
\]
By Young's inequality, $\norm{\mathrm e^\phi T_\delta\mathrm e^{-\phi}-T_\delta}_{\op}\le C_7\theta$. Since $\phi$ is bounded, $\mathrm e^\phi T_\delta\mathrm e^{-\phi}g\to\mathrm e^\phi T\mathrm e^{-\phi}g$ in $\cH$ for $g\in\cH$ as $\delta\downarrow0$. Hence $\norm{T_\delta}_{\op}\le1$ yields $\norm{\mathrm e^\phi T\mathrm e^{-\phi}}_{\op}\le1+C_7\theta$. Choose $c_1>0$ with $C_6c_1^2\le1/2$ and $q(1+C_7c_1)<1$. For $\theta\le c_1$ and $A\in\{Te,eT\}$, commutation of $e$ with $\mathrm e^\phi$ gives $\norm{\mathrm e^\phi A\mathrm e^{-\phi}}_{\op}\le q(1+C_7c_1)$. The two Neumann series give \eqref{eq:weight} with $C_5=2/(1-q(1+C_7c_1))$.
\end{proof}

For measurable $V\subset\rd$ set $D_V=\one_V b(I-T\one_V b)^{-1}$ and $W_V=D_V-\E D_V$. The proof of Lemma~\ref{lem:order} with $e=\one_V b$ gives $0\le D_V\le(q/\lambda)I$. Thus $W_V=W_V^*$ and $\norm{W_V}_{\op}\le2q/\lambda$. Since $(I-bT)D=b$ and $D_V(I-T\one_V b)=\one_V b$,
\begin{equation}
 D-D_V=(I-bT)^{-1}\one_{V^c}b(I-T\one_V b)^{-1}.
 \label{eq:cut}
\end{equation}
In \eqref{eq:cut} take $V=E_t$, $t>0$. With $\phi=-c_1\min\{d_E,t\}/L$, we have $\norm{\nabla\phi}_\infty\le c_1/L$, $\phi=0$ on $E$ and $\phi=-c_1t/L$ on $E_t^c$. The second term in \eqref{eq:weight} of Lemma~\ref{lem:weight} with $e=b$ gives
$\norm{\one_E(I-bT)^{-1}\one_{E_t^c}}_{\op}\le C_5\mathrm e^{-c_1t/L}$.
By \eqref{eq:cut} and $\norm{b(I-T\one_{E_t}b)^{-1}}_{\op}\le q/\lambda$, $\one_E(D-D_{E_t})$ and its expectation have norm at most $C_5(q/\lambda)e^{-c_1t/L}$. Their difference $\one_E(W-W_{E_t})$ has norm at most $2C_5(q/\lambda)e^{-c_1t/L}$. Taking adjoints and using $W-W_{E_t}=(W-W_{E_t})^*$ yields, with $C_8=4C_5/\lambda$,
\begin{equation}
 \norm{\one_E(W-W_{E_t})}_{\op}+\norm{(W-W_{E_t})\one_E}_{\op}
 \le C_8e^{-c_1t/L}\quad\text{for }t>0.
 \label{eq:truncate}
\end{equation}
For $0<t=\operatorname{dist}(E,F)<\infty$, $F\subset E_t^c$, so $\one_E D\one_F=\one_E(I-bT)^{-1}\one_{E_t^c}b\one_F$ has norm at most $C_5q e^{-c_1t/L}$. For $t=0$ use $\norm D_{\op}\le q/\lambda$ by \eqref{eq:order}. If either set is empty, $\one_E D\one_F=0$. Hence with $C_9=C_5+\lambda^{-1}$,
\begin{equation}
 \norm{\one_E D\one_F}_{\op}\le C_9 e^{-c_1\operatorname{dist}(E,F)/L}
 \quad\text{for }E,F\subset\rd\text{ measurable}.
 \label{eq:decayD}
\end{equation}

\begin{lemma}\label{lem:connected}
For all measurable $E,F\subset\rd$,
\begin{equation}
 \norm{\one_E M\one_F}_{\op}+\norm{\one_E\wt\cC\one_F}_{\op}
 \le C_{10} e^{-c_2\operatorname{dist}(E,F)/L}.
 \label{eq:connected}
\end{equation}
\end{lemma}
\begin{proof}
Let $E,F$ be nonempty and $\ell=\operatorname{dist}(E,F)$. Taking expectations in \eqref{eq:decayD} bounds $\norm{\one_E M\one_F}_{\op}$ by $C_9e^{-c_1\ell/L}$. If $\ell\le8\rho$, use $\norm{\wt\cC}_{\op}\le C_4$ and $e^{-c_1\ell/(8L)}\ge e^{-c_1\rho}$ since $L\ge1$. For $\ell>8\rho$ put $t=\ell/8$. In $\one_E WHW\one_F$ and $\one_E WHWHW\one_F$ from \eqref{eq:cap}, replace $\one_E W,W\one_F$ by $\one_E W_{E_t},W_{F_t}\one_F$. By \eqref{eq:truncate} and $\norm{W_V}_{\op}\le2q/\lambda$, the errors in operator norm are at most $C_{11}e^{-c_1t/L}\norm H_{\op}$ and $C_{11}e^{-c_1t/L}\norm H_{\op}^2$, respectively.

For measurable $V\subset\rd$ and each integer $n\ge1$, partition $V$ into countably many measurable sets $A$ of diameter at most $1/n$ and choose $x_A\in A$. For $g\in\cH$, $\sum_A b(x_A)\one_A g$ is $\sigma(a|_V)$-measurable and converges in $\cH$ to $\one_V bg$ as $n\to\infty$ by continuity of $b$ and dominated convergence. For any $\sigma$-field $\sigma(a|_V)\subseteq\mathcal F_*\subseteq\mathcal F$, approximation by simple functions shows that $\one_V b$ preserves $L^2(\Omega,\mathcal F_*;\cH)$. So does $W_V=\sum_{j\ge0}\one_V b(T\one_V b)^j-\E D_V$, since $T,\E D_V$ are deterministic and the series converges in operator norm. In particular, $W_Vg$ is $\sigma(a|_V)$-measurable and $\E[W_Vg]=0$ for deterministic $g\in\cH$.

For $g,h\in\cH$, the centered fields $H^*W_{E_t}g$ and $W_{F_t}h$ are independent since $\operatorname{dist}(E_t,F_t)\ge\ell-2t=3\ell/4>2\rho$. Thus $\E\ip{H^*W_{E_t}g}{W_{F_t}h}_{\cH}=0$, giving $\E[W_{E_t}HW_{F_t}]=0$. Set $J=E_{\ell/2}$. In $\one_E W_{E_t}HWHW_{F_t}\one_F$ split the output of the middle $W$ over $J$ and $J^c$ and approximate $W$ by
\[
 \one_J W_{J_t}+\one_{J^c}W_{(J^c)_t}.
\]
Applying \eqref{eq:truncate} on $J$ and $J^c$ bounds the error in $W$ by $2C_8e^{-c_1t/L}$ in operator norm. We have $d_E\le5\ell/8$ on $E_t\cup J_t$ and $d_E\ge7\ell/8$ on $F_t$. Also $d_E\le\ell/8$ on $E_t$ and $d_E\ge3\ell/8$ on $F_t\cup(J^c)_t$. Since $d_E$ is $1$-Lipschitz,
\[
 \operatorname{dist}(F_t,E_t\cup J_t)\ge\ell/4,\qquad
 \operatorname{dist}(E_t,F_t\cup(J^c)_t)\ge\ell/4 .
\]
Put $\mathcal D=\sigma(a|_{E_t\cup J_t})$. In the term containing $\one_J W_{J_t}$, use $(\one_J W_{J_t})^*=W_{J_t}\one_J$ and $W_{E_t}^*=W_{E_t}$. Since $H^*=H$ by \eqref{eq:H}, pairing with $g,h$ and taking expectations gives
\[
 \E\ip{v}{W_{F_t}\one_F h}_{\cH},\quad
 v=H W_{J_t}\one_J H W_{E_t}\one_E g .
\]
For a general bounded deterministic multiplier $H$, replace both factors $H$ in $v$ by $H^*$, with $\norm{H^*}_{\op}=\norm H_{\op}$. Both $W_{E_t}$ and $W_{J_t}$ preserve $L^2(\Omega,\mathcal D;\cH)$, so $v$ is $\mathcal D$-measurable. Since $\operatorname{dist}(F_t,E_t\cup J_t)\ge\ell/4>2\rho$, independence gives $\E[W_{F_t}\one_F h\mid\mathcal D]=0$. Thus $\E\ip{v}{W_{F_t}\one_F h}_{\cH}=0$.

For $\one_{J^c}W_{(J^c)_t}$ put $\mathcal D^\prime=\sigma(a|_{F_t\cup(J^c)_t})$. The expected inner product is
\[
 \E\ip{W_{E_t}\one_E g}{H\one_{J^c}W_{(J^c)_t}H W_{F_t}\one_F h}_{\cH}.
\]
Here $H\one_{J^c}W_{(J^c)_t}H W_{F_t}\one_F h$ is $\mathcal D^\prime$-measurable. Since $\operatorname{dist}(E_t,F_t\cup(J^c)_t)\ge\ell/4>2\rho$, $\E[W_{E_t}\one_E g\mid\mathcal D^\prime]=0$, so the expected inner product vanishes. With $\norm{W_V}_{\op}\le2q/\lambda$, the middle truncation error is at most $2C_8(2q/\lambda)^2e^{-c_1t/L}\norm H_{\op}^2$. Adding the outer errors and using $\norm H_{\op}\le\lambda^{-1}$ from \eqref{eq:H} and the bound for $M$ from \eqref{eq:decayD} proves \eqref{eq:connected} with $c_2=c_1/8$.
\end{proof}

\begin{lemma}\label{lem:analytic}
Each of the operators $M$ and $\wt\cC$ admits a smooth representative of its matrix symbol $B(p)$ satisfying
\begin{equation}
 \sup_{p\in\rd}|\partial^\alpha B(p)|\le C_{12}(C_{13}L)^{|\alpha|}|\alpha|!
 \quad\text{for }\alpha\in\mathbb N_0^d .
 \label{eq:derivs}
\end{equation}
In particular $z\mapsto B(z\omega/L)$ has a holomorphic extension bounded by $C_{14}$ on $|z|<c_3$, uniformly for real $\omega\in S^{d-1}$.
\end{lemma}
\begin{proof}
Let $B=M$ or $\wt\cC$ and $Q_i=L(i+[0,1)^d)$ for $i\in\Z^d$. By $\operatorname{dist}(Q_i,Q_j)\ge L(|i-j|-\sqrt d)$, \eqref{eq:connected} gives $\norm{\one_{Q_i}B\one_{Q_j}}_{\op}\le C_{15}e^{-c_4|i-j|}$. For $v\in\rd$ put $B_v=e^{-\ii v\cdot x}B e^{\ii v\cdot x}$. In $\one_{Q_i}B_v\one_{Q_j}$, factoring out $e^{\ii Lv\cdot(j-i)}$ leaves $e^{-\ii v\cdot(x-Li)}$ on $Q_i$ and $e^{\ii v\cdot(y-Lj)}$ on $Q_j$. Since $|x-Li|,|y-Lj|\le\sqrt d\,L$, the product rule bounds $\norm{\partial_v^\alpha(\one_{Q_i}B_v\one_{Q_j})}_{\op}$ for $k=|\alpha|$ by
\[
 C_{15} L^k(|i-j|+2\sqrt d)^k e^{-c_4|i-j|}\quad\text{for }i,j\in\Z^d .
\]
For $s=|i-j|+2\sqrt d$, $s^k\le k!(2/c_4)^k e^{c_4s/2}$. Since $e^{-c_4|i-j|/2}$ has uniformly bounded row and column sums, the Schur test shows that the blocks $\partial_v^\alpha(\one_{Q_i}B_v\one_{Q_j})$ define an operator $B^{[\alpha]}(v)$ of norm at most $C_{12}(C_{13}L)^k k!$. For $1\le\ell\le d$ and $h\ne0$, Taylor's formula on each block and the Schur test for $\alpha+2e_\ell$ give $\norm{(B^{[\alpha]}(v+he_\ell)-B^{[\alpha]}(v))/h-B^{[\alpha+e_\ell]}(v)}_{\op}\le |h|C_{12}(C_{13}L)^{k+2}(k+2)!/2$. Since $B^{[0]}(v)=B_v$, letting $h\to0$ yields $\partial_v^\alpha B_v=B^{[\alpha]}(v)$ by induction.

The symbol of $B_v$ is $B(p+v)$. Since the successive difference quotients of $B_v$ converge in operator norm, Plancherel gives convergence of the corresponding quotients of $B(p+v)$ in $L^\infty_p$. For $\eta\in C_c^\infty(\rd)$, applying $\partial_v^\alpha$ to $\int_{\rd}B(p)\eta(p-v)\dd p$ at $v=0$ gives $(-1)^k\int_{\rd}B(p)\partial^\alpha\eta(p)\dd p$. Hence the symbol of $B^{[\alpha]}(0)$ is the distributional derivative $\partial^\alpha B$, and \eqref{eq:derivs} holds with the essential supremum. Fix $0\le\psi\in C_c^\infty(\rd)$ with $\int\psi=1$ and put $B^{(\delta)}=(\delta^{-d}\psi(\cdot/\delta))*B$ for $\delta>0$. The same derivative bounds hold pointwise for $B^{(\delta)}$. For each $k\ge1$, the bounds through order $k+1$ give equicontinuity through order $k$. Arzel\`a--Ascoli on $\overline B_k(0)$ and a diagonal extraction give $B^{(\delta_n)}\to B_*$ in $C^k_{\mathrm{loc}}$ for every $k$ along one sequence $\delta_n\downarrow0$. Since $B^{(\delta_n)}$ converges to $B$ in distributions and to $B_*$ locally uniformly, $B_*=B$ almost everywhere. Two continuous representatives agreeing almost everywhere coincide at every point. We write $B$ for $B_*$, which satisfies \eqref{eq:derivs} pointwise.

For $|\omega|=1$, \eqref{eq:derivs} and $\sum_i|\omega_i|\le\sqrt d$ give $|\partial_t^k B(t\omega/L)|=L^{-k}|[(\omega\cdot\nabla)^kB](t\omega/L)|\le C_{12}(C_{13}\sqrt d)^k k!$. The Taylor remainder at zero after degree $k$ is at most $C_{12}(C_{13}\sqrt d\,|t|)^{k+1}$ and tends to zero for $|t|<(C_{13}\sqrt d)^{-1}$. On $|z|<c_3=(2C_{13}\sqrt d)^{-1}$ the Taylor series defines a holomorphic extension bounded by $C_{14}:=C_{12}\sum_{k\ge0}2^{-k}=2C_{12}$.
\end{proof}

\section{A fluctuation estimate and the quadratic remainder}\label{sec:fluc}

For $1\le p,\nu<\infty$ write $L^p_xL^\nu_\Omega=L^p(\rd;L^\nu(\Omega))$ and $\norm h_{p,\nu}=(\int_{\rd}(\E|h(z)|^\nu)^{p/\nu}\dd z)^{1/p}$. For vector fields, $\norm h_{2,2}=\norm h_{\cG}$. Duerinckx and Otto \cite[Theorem~6.1]{DO} proved an annealed Calder\'on--Zygmund estimate for local spatial averages. We use the following estimate of Josien and Otto \cite[Proposition~7.1(ii), (103)]{JO} for gradients. Let $v\in\dot H^1(\rd)$ almost surely. Suppose that $F,\nabla v\in\cG$ are real and $\sigma(a|_{\rd})$-measurable, $\norm F_{15,15}<\infty$ and $\Div(a\nabla v+F)=0$ in $\rd$ almost surely. Then
\begin{equation}
 \norm{\nabla v}_{15,10}\le C_{16}\norm{F}_{15,15}.
 \label{eq:JO}
\end{equation}
In the notation of \cite{JO}, \eqref{eq:JO} uses the spatial exponent $p=15$ and the probability exponents $r=15$ for $F$ and $r'=10$ for $\nabla v$. Thus $1<p<\infty$ and $1\le r'<r$. In both norms the inner integral is over $\Omega$.

The hypothesis of \cite[Section~3.2, (30)]{JO} allows finite-dimensional Gaussian fields. By \eqref{eq:field} and the white noise isometry, the covariance of $G$ has Fourier transform $\Phi(p)=\widehat C_0(p)\widehat C_0(p)^*$. Since $\widehat C_0$ decays rapidly, $b_0=(1+\sup_{p\in\rd}(1+|p|)^{d+1}|\Phi(p)|)^{1/2}$ is finite and
\[
 b_0^{-2}\Phi(p)\le (1+|p|)^{-d-1}I_s
 \quad\text{for }p\in\rd ,
\]
where $I_s$ is the identity on $\C^s$. Since $d+1=d+2\alpha$ for $\alpha=1/2$, the spectral density $b_0^{-2}\Phi$ of $G/b_0$ satisfies the hypothesis of Josien and Otto. The map $z\mapsto a_0(b_0z)$ takes $G(x)/b_0$ to $a(x)$, satisfies \eqref{eq:ell} and has Lipschitz constant at most $b_0\norm{\nabla a_0}_\infty$. Hence $C_{16}$ in \eqref{eq:JO} depends only on $d,\lambda,C_0,a_0$ and is uniform in $L$.

Let $s_L$ be the scalar convolution kernel of $S$. For $x\in\rd$ and $e\in\R^d$ with $|e|=1$, set
\begin{equation}
 s_{x,e}(z)=s_L(z-x)e,\qquad
 u_{x,e}=(I-Tb)^{-1}s_{x,e},\qquad
 r_x(z)=|z-x|/L\quad\text{for }z\in\rd .
 \label{eq:tests}
\end{equation}
As $2m>d$, $S(p)$ is real, even and in $L^1\cap L^2$. Fourier inversion and Plancherel give a real, even, continuous $s_L\in L^2$. Since $\norm{Tb}_{\op}\le q<1$, $u_{x,e}=\sum_{i\ge0}(Tb)^i s_{x,e}$ in $\cG$. Each term is real because $b$ is real and $T(p)$ is real and even.

\begin{lemma}\label{lem:test}
For $u_{x,e}$ and $r_x$ in \eqref{eq:tests}, there is a constant $c_5>0$ independent of $L,x,e$ such that
\begin{equation}
 \norm{e^{c_5 r_x}u_{x,e}}_{4,8}\le C_{17}L^{-3d/4}
 \quad\text{for }x\in\rd,\ |e|=1,\ L\ge1.
 \label{eq:test}
\end{equation}
\end{lemma}
\begin{proof}
Write $u=u_{x,e}$. The gamma integral for $S(p)$ and $\widehat p_{L^2t}(p)=e^{-L^2t|p|^2}$ give
\[
 s_L(z)=\frac1{(m-1)!}\int_0^\infty e^{-t}t^{m-1}p_{L^2t}(z)\dd t
 \quad\text{for }z\in\rd
\]
and $|s_L(z)|\le C_{18}L^{-d}e^{-c_6|z|/L}$, since $t/2+|z|^2/(4L^2t)\ge |z|/(\sqrt2 L)$ and $\int_0^\infty e^{-t/2}t^{m-1-d/2}\dd t<\infty$ for $m>d/2$. With $\sigma=\frac12\min\{c_1,c_6\}$, choose $\phi=\min\{\sigma r_x,A\}$ in \eqref{eq:weight} for $A>0$. Since $\norm{\nabla\phi}_\infty\le c_1/L$, the first term of \eqref{eq:weight} with multiplication operator $b$ gives $\norm{e^\phi u}_{\cH}\le C_5\norm{e^\phi s_{x,e}}_{\cH}$. As $e^{\phi(z)}|s_{x,e}(z)|\le C_{18}L^{-d}e^{-(c_6-\sigma)r_x(z)}$, the substitution $z=x+Ly$ yields $\norm{e^\phi s_{x,e}}_2\le C_{18}L^{-d/2}\norm{e^{-(c_6-\sigma)|\cdot|}}_2$ uniformly in $x,e,A$. By monotone convergence for $e^{2\phi}|u|^2$ as $A\to\infty$,
\begin{equation}
 \norm{e^{\sigma r_x}u}_{\cH}\le C_{19}L^{-d/2}
 \quad\text{almost surely}.
 \label{eq:u2}
\end{equation}
To apply \eqref{eq:JO}, set $h=s_{x,e}-Nbu$ and $F=-bh$. Since $u=s_{x,e}+Tbu$ and $T+N=K$, we have $u-h=Kbu$. By the definition of $K$, there is a real $v\in\dot H^1(\rd)$ with $\nabla v=u-h$ almost surely. Substituting $\nabla v=u-h$ and $F=-bh$ gives $a\nabla v+F=(u-h)-bu=(K-I)bu$. This flux belongs to $\ker K$ because $K^2=K$. Thus
\begin{equation}
 \Div(a\nabla v+F)=\Div\big(a(u-h)-bh\big)=0\quad\text{in }\rd .
 \label{eq:heq}
\end{equation}
Let $\mathcal N_L$ be the matrix kernel of $N$. Since $\norm N_{\op}\le1$ by \eqref{eq:split}, $\norm{Nbu}_2\le q\norm u_2$. Applying Plancherel entrywise to $N(p)=K(p)(1+L^2|p|^2)^{-2m}$ and setting $\zeta=Lp$ gives $\norm{\mathcal N_L}_2\le C_{20}L^{-d/2}$. Thus $\norm{Nbu}_\infty\le q\norm{\mathcal N_L}_2\norm u_2$ by Cauchy--Schwarz. Using \eqref{eq:u2} and $|s_L(z)|\le C_{18}L^{-d}e^{-c_6|z|/L}$ in $h=s_{x,e}-Nbu$ gives, almost surely,
\[
 \norm h_2\le C_{21}L^{-d/2},\qquad
 \norm h_\infty\le C_{22}L^{-d}.
\]
By \eqref{eq:u2} and the $L^2$ bound for $h$, both $F$ and $\nabla v$ belong to $\cG$. They are real and $\sigma(a|_{\rd})$-measurable by the series for $u$ following \eqref{eq:tests} and the identity $h=s_{x,e}-Nbu$. Moreover, $\norm h_{15,15}^{15}\le\E[\norm h_\infty^{13}\norm h_2^2]\le C_{22}^{13}C_{21}^2L^{-14d}$, so $\norm h_{15,15}\le C_{23}L^{-14d/15}$. Since $\norm F_{15,15}\le q\norm h_{15,15}$ and $\norm h_{15,10}\le\norm h_{15,15}$, \eqref{eq:JO} applied to the solution $v$ of \eqref{eq:heq} with $\nabla v=u-h$ and $F=-bh$ gives
\[
 \norm u_{15,10}\le\norm h_{15,10}+\norm{\nabla v}_{15,10}
 \le (1+qC_{16})\norm h_{15,15}\le C_{24}L^{-14d/15}.
\]

Set $\dd\mu_L(z)=L^{-d}\dd z$ and $\widetilde u=L^du$. For $w\in L^p_xL^\nu_\Omega$, $\norm{L^dw}_{L^p(\mu_L;L^\nu(\Omega))}=L^{d-d/p}\norm w_{p,\nu}$. Taking $L^2(\Omega)$ norms in \eqref{eq:u2} and using $\norm u_{15,10}\le C_{24}L^{-14d/15}$, we obtain
\[
 \norm{e^{\sigma r_x}\widetilde u}_{L^2(\mu_L\times\mathbb P)}\le C_{19},\qquad
 \norm{\widetilde u}_{L^{15}(\mu_L;L^{10}(\Omega))}\le C_{24}.
\]
We apply H\"older's inequality first in probability and then in space to the identity
\[
 e^{\sigma r_x/32}|\widetilde u|
 =\big(e^{\sigma r_x}|\widetilde u|\big)^{1/16}|\widetilde u|^{15/16}e^{-\sigma r_x/32}.
\]
In $\Omega$ the exponents are $32$ and $32/3$, with $1/32+3/32=1/8$. Indeed, $32/16=2$ and $(32/3)(15/16)=10$. In $z$ we use $32$, $16$ and $32/5$, with $1/32+1/16+5/32=1/4$. The substitution $y=(z-x)/L$ gives $\norm{e^{-\sigma r_x/32}}_{L^{32/5}(\mu_L)}=\norm{e^{-\sigma|\cdot|/32}}_{32/5}$. Thus $\norm{e^{\sigma r_x/32}\widetilde u}_{L^4(\mu_L;L^8(\Omega))}\le C_{19}^{1/16}C_{24}^{15/16}\norm{e^{-\sigma|\cdot|/32}}_{32/5}$. Rescaling gives \eqref{eq:test} with $c_5=\sigma/32$, since $L^{-d}L^{d/4}=L^{-3d/4}$.
\end{proof}

For $j\in\Z^d$ set $I_j=j+[0,1)^d$. The cubes $I_j$ are disjoint, so the $\sigma$-fields $\mathcal F_\xi(I_j)$ are independent. On a product space take an independent copy $\xi'$ of $\xi$ and set
\[
 \xi^{(j)}(h)=\xi(\one_{I_j^c} h)+\xi'(\one_{I_j} h)
 \quad\text{for }h\in L^2(\rd;\R^r).
\]
For $Y=\mathcal Y(\xi)$ measurable, set $Y^{(j)}=\mathcal Y(\xi^{(j)})$. Whenever a resampled variable occurs, $\E$ and $\norm{\cdot}_{L^p(\Omega)}$ include integration over both $\xi$ and $\xi'$. For $\xi$ and $\xi^{(j)}$, extend the integrals in \eqref{eq:field} from $\mathbb Q^d$ by continuity, using the zero path on the exceptional null set. The resulting $G$ and $G^{(j)}$ are measurable in $C(\rd;\R^s)$ with the topology of locally uniform convergence. Indeed, uniform continuity on each $\mathbb Q^d\cap[-n,n]^d$ is a countable condition, and rational evaluations generate the Borel $\sigma$-field. We use the Efron--Stein variance inequality \cite{ES,St} twice.

\begin{lemma}\label{lem:resample}
Every real $Y\in L^4(\Omega)$ determined by $\xi$ satisfies
\begin{equation}
 \norm{Y-\E Y}_{L^4(\Omega)}^2
 \le C_{25}\sum_{j\in\Z^d}\norm{Y-Y^{(j)}}_{L^4(\Omega)}^2.
 \label{eq:resample}
\end{equation}
\end{lemma}
\begin{proof}
Enumerate $\Z^d$ as $(j_n)_{n\ge1}$. Let $\mathcal F_0$ be trivial and $\mathcal F_n=\bigvee_{i=1}^n\mathcal F_\xi(I_{j_i})$. For real $Z\in L^2(\Omega)$ determined by $\xi$, $\mathcal F_\xi(I_{j_n})$ is independent of $\sigma(Z^{(j_n)})\vee\mathcal F_{n-1}$. Resampling on $I_{j_n}$ preserves the law of $Z$ given $\mathcal F_{n-1}$. Hence $\E[Z^{(j_n)}\mid\mathcal F_n]=\E[Z^{(j_n)}\mid\mathcal F_{n-1}]=\E[Z\mid\mathcal F_{n-1}]$, so
\[
 \E[Z\mid\mathcal F_n]-\E[Z\mid\mathcal F_{n-1}]
 =\E[Z-Z^{(j_n)}\mid\mathcal F_n]\quad\text{for }n\ge1 .
\]
Set $\mathcal F_\infty=\sigma(\bigcup_n\mathcal F_n)$. For $h\in L^2(\rd;\R^r)$, $\sum_{i=1}^n\xi(\one_{I_{j_i}}h)\to\xi(h)$ in $L^2(\Omega)$ by the white noise isometry. Thus $Z$ is $\mathcal F_\infty$-measurable up to null sets. By martingale convergence, $\E[Z\mid\mathcal F_n]\to Z$ in $L^2(\Omega)$ as $n\to\infty$. Orthogonality of the differences and conditional Jensen's inequality give $\operatorname{Var}Z=\sum_n\E|\E[Z-Z^{(j_n)}\mid\mathcal F_n]|^2\le\sum_j\E|Z-Z^{(j)}|^2$.
Put $Y_0=Y-\E Y$, $Y_0^{(j)}=Y^{(j)}-\E Y$ and $V=\sum_j\norm{Y-Y^{(j)}}_{L^4(\Omega)}^2$. We may assume $V<\infty$. Taking $Z=Y_0$ gives $\E Y_0^2\le\sum_j\E|Y-Y^{(j)}|^2\le V$. Since $Y_0^{(j)}$ has the law of $Y_0$, $\norm{Y_0+Y_0^{(j)}}_{L^4(\Omega)}\le2\norm{Y_0}_{L^4(\Omega)}$. For $Z=Y_0^2$ we have $\E Y_0^4=(\E Y_0^2)^2+\operatorname{Var}Z$. Factoring $Z-Z^{(j)}$ and applying Cauchy--Schwarz gives
\[
 \E Y_0^4\le V^2+
 \sum_j\E\big[|Y_0-Y_0^{(j)}|^2|Y_0+Y_0^{(j)}|^2\big]
 \le V^2+4V\norm{Y_0}_{L^4(\Omega)}^2 .
\]
Thus $(\norm{Y_0}_{L^4(\Omega)}^2-2V)^2\le5V^2$, which gives \eqref{eq:resample} with $C_{25}=2+\sqrt5$.
\end{proof}

Put $Z=SWS$. For real unit vectors $e,e'\in\R^d$ define the matrix kernel $Z(x,y)$ by
\begin{equation}
 e^t Z(x,y)e'=\ip{s_{x,e}}{W s_{y,e'}}_{\cH}
 \quad\text{for }x,y\in\rd,\quad |e|=|e'|=1 .
 \label{eq:Zker}
\end{equation}
For $g,h\in L^1(\rd;\C^d)\cap\cH$, $Sg=\int_{\rd}s_L(\cdot-y)g(y)\dd y$ in $\cH$ since $\int_{\rd}\norm{s_L(\cdot-y)g(y)}_2\dd y=\norm{s_L}_2\norm g_1$. By $S=S^*$ and \eqref{eq:Zker} in the standard basis,
\[
 \ip{h}{SWSg}_{\cH}=\ip{Sh}{WSg}_{\cH}
 =\int_{\rd}\int_{\rd} h(x)^* Z(x,y)g(y)\dd y\,\dd x .
\]
By Cauchy--Schwarz, $|Z(x,y)|\le\norm{s_L}_2^2\norm W_{\op}$, ensuring absolute convergence. By \eqref{eq:Zker}, continuity of translations in $L^2$ gives continuity in $(x,y)$ for each realization. Since $W s_{y,e'}$ is strongly measurable, each entry is measurable for fixed $x,y$. Hence $Z(x,y)$ is jointly measurable in $(x,y,\omega)$.

\begin{lemma}\label{lem:Z}
For each $L\ge1$, the kernel $Z(x,y)$ defined in \eqref{eq:Zker} satisfies
\begin{equation}
 \big(\E|Z(x,y)|^4\big)^{1/4}
 \le C_{26} L^{-3d/2} e^{-c_5|x-y|/L}\quad\text{for }x,y\in\rd ,
 \label{eq:Zdec}
\end{equation}
and $Z=SWS$ satisfies
\begin{equation}
 \norm{Zg}_{2,4}\le C_{27}L^{-d/2}\norm g_{\cH}\quad\text{for }g\in\cH,
 \qquad
 \norm{Zh}_{\cG}\le C_{27}L^{-d/2}\norm h_{2,4}
 \quad\text{for }h\in L^2_x L^4_\Omega .
 \label{eq:Z}
\end{equation}
\end{lemma}
\begin{proof}
For $x,y,e,e'$ as in \eqref{eq:Zker}, put $Y=\ip{s_{x,e}}{D s_{y,e'}}_{\cH}$. By \eqref{eq:D}, $Y$ is a real functional of $\xi$, $|Y|\le(q/\lambda)\norm{s_L}_2^2$ and $Y-\E Y=e^t Z(x,y)e'$. Write $b^{(j)}=I-a_0(G^{(j)})$. Since $(I-bT)D=b$ and $D^{(j)}(I-Tb^{(j)})=b^{(j)}$, we have
\[
 D-D^{(j)}=(I-bT)^{-1}(b-b^{(j)})(I-Tb^{(j)})^{-1}
 \quad\text{for }j\in\Z^d .
\]
By \eqref{eq:tests}, $\big((I-bT)^{-1}\big)^*s_{x,e}=u_{x,e}$ and $(I-Tb^{(j)})^{-1}s_{y,e'}=u_{y,e'}^{(j)}$. Hence
\begin{equation}
 Y-Y^{(j)}
 =\ip{u_{x,e}}{(b-b^{(j)})u_{y,e'}^{(j)}}_{\cH}
 \quad\text{for }j\in\Z^d .
 \label{eq:Y}
\end{equation}
Set $V_j=\{z:\operatorname{dist}(z,I_j)\le\rho\}$. For $z\notin V_j$, $C_0(z-\cdot)$ vanishes on $I_j$. Thus $|b(z)-b^{(j)}(z)|\le2q\one_{V_j}(z)$ a.s. for a.e. $z$ by \eqref{eq:field} and \eqref{eq:ell}. Put $\alpha_x(z)=\norm{u_{x,e}(z)}_{L^8(\Omega)}$, $\beta_y(z)=\norm{u_{y,e'}(z)}_{L^8(\Omega)}$. For bounded measurable $E$ and integers $n\ge1$, $w\mapsto\int_E\min\{|w|^8,n\}$ is Lipschitz on $\cH$. Since $u_{y,e'}^{(j)}$ and $u_{y,e'}$ have the same law in $\cH$, Fubini and arbitrariness of $E$ give $\E\min\{|u_{y,e'}^{(j)}(z)|^8,n\}=\E\min\{|u_{y,e'}(z)|^8,n\}$ for a.e. $z$, simultaneously for all $(j,n)\in\Z^d\times\mathbb N$. By monotone convergence as $n\to\infty$, $\norm{u_{y,e'}^{(j)}(z)}_{L^8(\Omega)}=\beta_y(z)$. Applying Minkowski's and H\"older's inequalities to \eqref{eq:Y} and using $q\le1$ gives
\[
 \norm{Y-Y^{(j)}}_{L^4(\Omega)}
 \le 2\int_{V_j}\alpha_x(z)\beta_y(z)\dd z .
\]
As $V_j\subset j+[-\rho,1+\rho]^d$, $|V_j|\le(1+2\rho)^d$ and $\sum_j\one_{V_j}\le(2+2\rho)^d$. Thus $\sum_j(\int_{V_j}\alpha_x\beta_y)^2\le (1+2\rho)^d(2+2\rho)^d\norm{\alpha_x\beta_y}_2^2$ by Cauchy--Schwarz. Using \eqref{eq:resample}, then H\"older's inequality and $r_x(z)+r_y(z)\ge|x-y|/L$, we get
\[
 \norm{Y-\E Y}_{L^4(\Omega)}
 \le C_{28}\norm{\alpha_x\beta_y}_2
 \le C_{28}e^{-c_5|x-y|/L}
 \norm{e^{c_5r_x}\alpha_x}_4\norm{e^{c_5r_y}\beta_y}_4 .
\]
By \eqref{eq:test}, $\norm{e^{c_5r_x}\alpha_x}_4\norm{e^{c_5r_y}\beta_y}_4\le C_{17}^2L^{-3d/2}$. Summing over $e=e_i,e'=e_j$ gives \eqref{eq:Zdec} since $|Z(x,y)|\le\sum_{i,j=1}^d|e_i^t Z(x,y)e_j|$. Put $\kappa_L(z)=C_{26}L^{-3d/2}e^{-c_5|z|/L}$, so $\norm{\kappa_L}_1=C_{27}L^{-d/2}$ with $C_{27}=C_{26}\norm{e^{-c_5|\cdot|}}_1$.\par First take bounded simple fields of bounded spatial support. For $h(y,\omega)=\sum_{i=1}^N g_i(y)\one_{A_i}(\omega)$ with deterministic simple $g_i$ and $A_i\in\mathcal F$, the kernel representation applies to each $g_i$ for each realization. Thus $(Zh)(x)=\int_{\rd}Z(x,y)h(y)\dd y$ almost everywhere. For deterministic $g$, Minkowski's inequality and \eqref{eq:Zdec} give $\norm{(Zg)(x)}_{L^4(\Omega)}\le(\kappa_L*|g|)(x)$, so Young's inequality gives the first bound in \eqref{eq:Z}. For random $h$, H\"older's inequality gives
\[
 \norm{Z(x,y)h(y)}_{L^2(\Omega)}
 \le \norm{Z(x,y)}_{L^4(\Omega)}\norm{h(y)}_{L^4(\Omega)}
 \quad\text{for a.e. }x,y\in\rd .
\]
Hence $\norm{(Zh)(x)}_{L^2(\Omega)}\le\int_{\rd}\kappa_L(x-y)\norm{h(y)}_{L^4(\Omega)}\dd y$ by Minkowski's inequality. Young's inequality gives the second bound in \eqref{eq:Z}, even if $h$ depends on $Z$. For general $g,h$, take simple approximations $g_n\to g$ in $\cH$ and $h_n\to h$ in $L^2_xL^4_\Omega$. By \eqref{eq:Z} for differences, $(Zg_n)$ is Cauchy in $L^2_xL^4_\Omega$ and $(Zh_n)$ in $\cG$. The limits are $Zg,Zh$ since $\norm w_{\cG}\le\norm w_{2,4}$ and $SWS$ is bounded on $\cG$.
\end{proof}

\begin{lemma}\label{lem:U}
The operator $U$ of \eqref{eq:H} satisfies
\begin{equation}
 \norm{Uh}_{2,4}\le C_{29}\norm h_{2,4}\quad\text{for }h\in L^2_x L^4_\Omega,\quad L\ge1.
 \label{eq:U}
\end{equation}
\end{lemma}
\begin{proof}
Write $a_*(p)=1-S(p)^2n(p)^tM(p)n(p)$ for $p\ne0$. By \eqref{eq:order} and the continuity of $M$ from Lemma~\ref{lem:analytic}, $a_*(p)\ge\lambda$. For $|\beta|\le d+2$, \eqref{eq:derivs} gives $|\partial^\beta M|\le C_{30}L^{|\beta|}$ and \eqref{eq:split} gives $|p|^{|\beta|}|\partial^\beta S^2|\le C_{31}(1+L|p|)^{-4m}$. Since $\partial^\beta n$ is homogeneous of degree $-|\beta|$, terms in $|p|^{|\alpha|}\partial^\alpha(1-a_*)$ with $j$ derivatives on $M$ are $O((L|p|)^j(1+L|p|)^{-4m})$, uniformly bounded for $j\le|\alpha|\le d+2<4m$. Since $K$ is homogeneous of degree zero, differentiating $a_*U=K$ from \eqref{eq:H} yields by induction on $|\alpha|$
\begin{equation}
 |p|^{|\alpha|}|\partial^\alpha U(p)|\le C_{32}
 \quad\text{for }p\ne0,\quad |\alpha|\le d+2 .
 \label{eq:mikh}
\end{equation}

We follow the vector-valued Calder\'on--Zygmund argument of Benedek, Calder\'on and Panzone \cite{BCP}. Fix $\chi\in C_c^\infty(\rd)$ depending only on $d$, supported in $1/2\le|p|\le2$, with $\sum_{j\in\Z}\chi(2^{-j}p)=1$ for $p\ne0$. Set $\widehat k_j(p)=\chi(2^{-j}p)U(p)$. In Fourier inversion set $p=2^j\zeta$. For $\partial_i k_j$ the integrand acquires a factor $\ii 2^j\zeta_i$. By \eqref{eq:mikh}, $\chi(\zeta)U(2^j\zeta)$ and $\zeta_i\chi(\zeta)U(2^j\zeta)$ have uniformly bounded derivatives through order $d+2$ for all $j,L$. Integrating by parts $d+2$ times along $z/|z|$ for $2^j|z|\ge1$ and taking absolute values otherwise gives
\[
 |\nabla^\ell k_j(z)|\le C_{33}2^{j(d+\ell)}
 (1+2^j|z|)^{-d-2}\quad\text{for }\ell=0,1,\quad z\in\rd .
\]
For integers $a'\le b'$ put $k=\sum_{j=a'}^{b'}k_j$. Summing over $2^j|z|\le1$ and $2^j|z|>1$ separately yields $|\nabla k(z)|\le C_{34}|z|^{-d-1}$ for $z\ne0$. At most three indices $j$ satisfy $1/2\le2^{-j}|p|\le2$. As $|p|^{|\beta|}|\partial^\beta[\chi(2^{-j}p)]|\le2^{|\beta|}\norm{\partial^\beta\chi}_\infty$, the product rule gives \eqref{eq:mikh} for $\widehat k$ uniformly in $a',b',L$ after enlarging $C_{32}$. The scalar Mihlin theorem \cite[Chapter~IV]{Stein} applied entrywise bounds convolution by $k$ on $L^4(\rd;\C^d)$. By Fubini the bound holds on $L^4_x(B)$ for $B=L^4(\Omega;\C^d)$.

For $h\in L^1_x(B)\cap L^4_x(B)$ and $\tau>0$, take the maximal dyadic cubes $J$ with $\int_J\norm{h(z)}_B\dd z>\tau|J|$. Set $g=|J|^{-1}\int_J h$ on each $J$ and $g=h$ off their union. The average of $\norm{h(\cdot)}_B$ on the parent of $J$ is at most $\tau$, so $\norm{g(z)}_B\le2^d\tau$ on $J$. Off the union, $\norm{g(z)}_B\le\tau$ a.e. by dyadic differentiation. By Jensen, $\norm g_{L^1_x(B)}\le\norm h_{L^1_x(B)}$, whence $\norm g_{L^4_x(B)}^4\le(2^d\tau)^3\norm h_{L^1_x(B)}$. Put $b_J=\one_J(h-g)$. Then $\int_J b_J=0$ and $\sum_J\norm{b_J}_{L^1_x(B)}\le2\norm h_{L^1_x(B)}$.\par Let $z_J$ be the center of $J$ and $J^*$ its concentric dilate by $4\sqrt d$. By cancellation, $(k*b_J)(z)=\int_J[k(z-y)-k(z-z_J)]b_J(y)\dd y$. For $z\notin J^*$ and $y\in J$, $|y-z_J|\le|z-z_J|/4$, so the segment joining $z-y$ to $z-z_J$ stays at distance at least $3|z-z_J|/4$ from zero. Hence $|k(z-y)-k(z-z_J)|\le C_{34}(4/3)^{d+1}|y-z_J||z-z_J|^{-d-1}$. Integrating against $\norm{b_J(y)}_B$ on $J$ and then over $z\notin J^*$ gives
\[
 \int_{(J^*)^c}\norm{(k*b_J)(z)}_B\dd z
 \le C_{35}\norm{b_J}_{L^1_x(B)} .
\]
Indeed, for $a_J=\operatorname{diam}(J)$, $|z-z_J|\ge2a_J$ outside $J^*$ and $a_J\int_{2a_J}^\infty t^{-2}\dd t=1/2$. Set $E=\bigcup_J J^*$. By disjointness, $\tau\sum_J|J|\le\norm h_{L^1_x(B)}$, so $|E|\le(4\sqrt d)^d\sum_J|J|\le C_{36}\tau^{-1}\norm h_{L^1_x(B)}$. Since $E^c\subset(J^*)^c$ for every $J$, summing the integral estimates gives $\sum_J\int_{E^c}\norm{(k*b_J)(z)}_B\dd z\le2C_{35}\norm h_{L^1_x(B)}$. Chebyshev's inequality yields
\[
 \left|\left\{z\notin E:\left\|\sum_J(k*b_J)(z)\right\|_B>\tau/2\right\}\right|
 \le \frac{4C_{35}}{\tau}\norm h_{L^1_x(B)} .
\]
Since $\norm g_{L^4_x(B)}^4\le(2^d\tau)^3\norm h_{L^1_x(B)}$, Chebyshev's inequality and the $L^4_x(B)$ convolution bound give $|\{z:\norm{(k*g)(z)}_B>\tau/2\}|\le(2/\tau)^4\norm{k*g}_{L^4_x(B)}^4=O(\tau^{-1}\norm h_{L^1_x(B)})$. As $k\in L^1$, $k*h=k*g+\sum_J k*b_J$ in $L^1_x(B)$. Adding the two level set bounds and $|E|$ yields
\[
 |\{z:\norm{(k*h)(z)}_B>\tau\}|
 \le C_{36}\tau^{-1}\norm h_{L^1_x(B)}
 \quad\text{for }\tau>0 ,
\]
after enlarging $C_{36}$. In the Marcinkiewicz interpolation argument, split $h$ on $\{z:\norm{h(z)}_B>\tau\}$ and its complement. The weak $(1,1)$ bound on the first part and the strong $(4,4)$ bound on the second give the strong $(2,2)$ bound. This estimate and density of $L^1_x(B)\cap L^4_x(B)$ in $L^2_x(B)$ yield $\norm{k*h}_{2,4}\le C_{29}\norm h_{2,4}$ uniformly in $a',b',L$. For $h\in L^2_x(B)\subset\cG$ set $h_n=\sum_{j=-n}^n k_j*h$. Since $\sum_{j=-n}^n\chi(2^{-j}p)$ is uniformly bounded and tends to $1$ for $p\ne0$, Plancherel and dominated convergence give $h_n\to Uh$ in $\cG$ as $n\to\infty$. Along a subsequence $h_{n_i}\to Uh$ a.e. on $\rd\times\Omega$. Applying Fatou's lemma in $\Omega$ to $|h_{n_i}|^4$ and then in $x$ to $(\E|h_{n_i}|^4)^{1/2}$ gives $\norm{Uh}_{2,4}^2\le\liminf_{i\to\infty}\norm{h_{n_i}}_{2,4}^2\le C_{29}^2\norm h_{2,4}^2$, proving \eqref{eq:U}.
\end{proof}

\begin{proposition}\label{prop:low}
For every $L\ge1$,
\begin{equation}
 \esssup_{|p|\le1/L}|\cC(p)-\wt\cC(p)|\le C_{37}L^{-2d}.
 \label{eq:low}
\end{equation}
\end{proposition}
\begin{proof}
Let $g\in\cH$ with $\supp\widehat g\subset\{|p|\le1/L\}$. Set $\widehat h(p)=S(p)^{-1}\widehat g(p)$ for $|p|\le1/L$ and $\widehat h(p)=0$ otherwise. By \eqref{eq:split}, $S(p)\ge2^{-m}$ on $|p|\le1/L$, so $g=Sh$ and $\norm h_{\cH}\le2^m\norm g_{\cH}$. With $X=KSQ$ from \eqref{eq:split} and $H=SUS$ from \eqref{eq:H}, we obtain $XWQHWg=KSQWQ\,SUS\,WSh$. Since $SQ=QS$ and $Z=SWS$,
\[
 XWQHWg=KQ Z Q U Z h .
\]
The first bound in \eqref{eq:Z} gives $\norm{Zh}_{2,4}\le C_{27}L^{-d/2}\norm h_{\cH}$ for deterministic $h$. Since $Q=I-P$ and $\norm{Pw}_{2,4}\le\norm w_{2,4}$ by Jensen's inequality, \eqref{eq:U} gives $\norm{QUZh}_{2,4}\le2\norm{UZh}_{2,4}\le2C_{29}\norm{Zh}_{2,4}$. Thus $QUZh\in L^2_xL^4_\Omega$. The second bound in \eqref{eq:Z} allows this input to depend on $Z$. Applying it to $QUZh$ and using $\norm{KQ}_{\op}\le1$ on $\cG$ gives
\[
 \norm{XWQHWg}_{\cG}
 \le 2C_{27}L^{-d/2}\norm{UZh}_{2,4}
 \le 2C_{27}^2 C_{29} L^{-d}\norm h_{\cH}.
\]
Thus $\norm{XWQHWg}_{\cG}\le2^{m+1}C_{27}^2 C_{29}L^{-d}\norm g_{\cH}$ since $\norm h_{\cH}\le2^m\norm g_{\cH}$. Set $C_{37}=2^{2m+2}C_{27}^4 C_{29}^2/\lambda$. With $0\le R\le\lambda^{-1}I$ from \eqref{eq:R}, \eqref{eq:square} gives
\[
 0\le \ip{g}{(\cC-\wt\cC)g}_{\cH}
 \le C_{37}L^{-2d}\norm g_{\cH}^2 .
\]
Let $\Pi_L$ be the Fourier projection onto $|p|\le1/L$. Taking $g=\Pi_L f$ for $f\in\cH$ shows that $0\le\Pi_L(\cC-\wt\cC)\Pi_L\le C_{37}L^{-2d}I$. By Plancherel, $\norm{\Pi_L(\cC-\wt\cC)\Pi_L}_{\op}$ equals the essential supremum of $|\cC(p)-\wt\cC(p)|$ on $|p|\le1/L$, proving \eqref{eq:low}.
\end{proof}

\section{The expansion at the origin}\label{sec:taylor}

At scale $L=2^j$, \eqref{eq:low} bounds the difference between $\cC$ and $\wt\cC$ by $C_{37}2^{-2dj}$ for almost every $|p|\le2^{-j}$. To transfer this estimate to $\cB$ by \eqref{eq:square}, we need a Taylor estimate for a sequence of approximations on shrinking balls. We first prove the estimate for an arbitrary positive integer $k$.

\begin{lemma}\label{lem:sum}
Let $k\ge1$ be an integer, $0<\gamma<1/4$ and $B$ a bounded measurable matrix function on $|p|<\gamma$. For each $j\ge0$ let $F_j$ be a smooth matrix function on $|p|<\gamma 2^{-j}$ such that
\begin{equation}
 \esssup_{|p|<\gamma 2^{-j}} |B(p)-F_j(p)|\le C_{38}2^{-kj}.
 \label{eq:dyad}
\end{equation}
Suppose that for every real unit vector $\omega$, $z\mapsto F_j(2^{-j}z\omega)$ extends holomorphically to $|z|<\gamma$ with a bound $C_{39}$ independent of $j,\omega$. Then there are homogeneous matrix polynomials $P_\ell$ of degree $\ell$, $0\le\ell<k$, such that
\begin{equation}
 \left| B(p)-\sum_{\ell=0}^{k-1}P_\ell(p)\right|
 \le C_{40}|p|^k\log^{k+1}(2/|p|)
 \quad\text{for almost every }0<|p|<\gamma/16 .
 \label{eq:point}
\end{equation}
Here the constants $C_{40},\ldots,C_{49}$ depend only on $d,k,\gamma,C_{38},C_{39}$.
\end{lemma}

\begin{proof}
On $|p|<\gamma 2^{-j-1}$ set $D_j=F_{j+1}-F_j$. By \eqref{eq:dyad} at $j$ and $j+1$, $|D_j|\le2C_{38}2^{-kj}$ almost everywhere on this ball. A strict violation would persist on an open set by continuity of $D_j$, so the bound holds everywhere. Fix $\omega\in S^{d-1}$. For $i=j,j+1$ let $f_i$ be the holomorphic extension of $t\mapsto F_i(2^{-i}t\omega)$. Then $\psi_j(z)=f_{j+1}(2z)-f_j(z)$ satisfies $|\psi_j(z)|\le2C_{39}$ for $|z|<\gamma/2$ and $\psi_j(t)=D_j(2^{-j}t\omega)$ for $t\in(-\gamma/2,\gamma/2)$. Let $T_j$ be the Taylor polynomial of $\psi_j$ at zero of order $N_j=k(j+1)$. By Cauchy's estimate on $|z|=3\gamma/8$, the Taylor tail on $|z|\le\gamma/8$ is bounded by $2C_{39}\sum_{\nu>N_j}3^{-\nu}=C_{39}3^{-N_j}$. Since $3^{-N_j}\le 2^{-kj}$,
\[
 \sup_{|z|\le \gamma/8}|\psi_j(z)-T_j(z)|\le C_{41}2^{-kj}.
\]
For $t\in[-\gamma/8,\gamma/8]$, we have $|T_j(t)|\le|D_j(2^{-j}t\omega)|+|\psi_j(t)-T_j(t)|$. Thus $|T_j(t)|\le C_{42}2^{-kj}$ with $C_{42}=2C_{38}+C_{41}$. For $|z|\le\gamma/16$, the circle $|w-z|=\gamma/16$ lies in $|w|\le\gamma/8$. Applying Cauchy's estimate to $\psi_j-T_j$ on this circle yields $|(\psi_j-T_j)^{(\ell)}(z)|\le C_{43}2^{-kj}$ for $0\le\ell\le k$, where $C_{43}=C_{41}k!(16/\gamma)^k$.

To estimate $T_j'$ we use Bernstein's inequality (cf.\ \cite{KNT}, formula~(2) on $[-1,1]$). Fix $b_*>0$ and an integer $N\ge1$. For a complex polynomial $T_*$ of degree at most $N$ with $|T_*|\le M_*$ on $[-b_*,b_*]$, we prove the bound $|T_*'(t)|\le eNM_*/\sqrt{b_*^2-t^2}$ for $t\in(-b_*,b_*)$. Indeed,
$w^N T_*(b_*(w+w^{-1})/2)$ is a polynomial bounded by $M_*$ on $|w|=1$. For $z\in\C$ take $w=e^{\ii z}$ if $\operatorname{Im}z\ge0$ and $w=e^{-\ii z}$ otherwise. Since $|w|=e^{-|\operatorname{Im}z|}$, the maximum principle gives $|T_*(b_*\cos z)|\le M_*e^{N|\operatorname{Im}z|}$. For real $z$, Cauchy's estimate on $|\zeta-z|=1/N$ gives $|\frac{\mathrm d}{\mathrm dz}T_*(b_*\cos z)|\le eNM_*$. For $t=b_*\cos z$, $0<z<\pi$, the chain rule yields $b_*\sin z\,|T_*'(t)|\le eNM_*$ with $b_*\sin z=\sqrt{b_*^2-t^2}$.

Put $b_i=\gamma/8-i\gamma/(16k)$ for $0\le i\le k$. For $1\le i\le k$ apply the derivative bound with $b_*=b_{i-1}$ and $N=N_j$ to $v^*T_j^{(i-1)}w$ for complex unit vectors $v,w$. Taking the supremum over $v,w$ and then over $t\in[-b_i,b_i]$ gives
\[
 \sup_{|t|\le b_i}|T_j^{(i)}(t)|
 \le\frac{eN_j}{\sqrt{b_{i-1}^2-b_i^2}}
       \sup_{|t|\le b_{i-1}}|T_j^{(i-1)}(t)|
 \quad\text{for }1\le i\le k .
\]
As $\sqrt{b_{i-1}^2-b_i^2}\ge b_{i-1}-b_i=\gamma/(16k)$, iteration gives $|T_j^{(\ell)}(t)|\le C_{42}2^{-kj}(16ekN_j/\gamma)^\ell$ for $|t|\le b_k=\gamma/16$ and $0\le\ell\le k$. Using $|(\psi_j-T_j)^{(\ell)}(t)|\le C_{43}2^{-kj}$ and $N_j=k(j+1)$ gives $|\psi_j^{(\ell)}(t)|\le C_{44}2^{-kj}(1+j)^\ell$. Differentiating $D_j(t\omega)=\psi_j(2^jt)$ introduces the factor $2^{j\ell}$, so
\begin{equation}
 \left|\frac{\mathrm d^\ell}{\mathrm dt^\ell}D_j(t\omega)\right|
 \le C_{44} 2^{(\ell-k)j}(1+j)^\ell
 \quad\text{for }|t|\le (\gamma/16)2^{-j},\quad 0\le\ell\le k.
 \label{eq:dyadder}
\end{equation}

For a smooth matrix function $F$ near zero, write $[F]_\ell(p)=\sum_{|\alpha|=\ell}\partial^\alpha F(0)p^\alpha/\alpha!$ for its homogeneous Taylor term of degree $\ell$. By \eqref{eq:dyadder} the series
\[
 P_\ell=[F_0]_\ell+\sum_{j=0}^\infty [D_j]_\ell\quad\text{for }0\le\ell<k
\]
converges uniformly on $S^{d-1}$. Indeed, $\ell![D_j]_\ell(\omega)$ is the $\ell$th derivative of $D_j(t\omega)$ at zero. Its norm is at most $C_{44}2^{-(k-\ell)j}(1+j)^\ell$, summable in $j$ for $\ell<k$. The partial sum through $j=J-1$ is $[F_J]_\ell$. The restrictions to $S^{d-1}$ of homogeneous matrix polynomials of degree $\ell$ form a finite-dimensional subspace, closed in the uniform norm. Hence $P_\ell$ extends uniquely by homogeneity to a polynomial of degree $\ell$. Cauchy's estimate on $|z|=\gamma/2$ gives $|[F_0]_\ell(\omega)|\le C_{39}(2/\gamma)^\ell$. Adding the bounds for $[D_j]_\ell$ controls $\max_{|\omega|=1}|P_\ell(\omega)|$ in terms of $d,k,\gamma,C_{38},C_{39}$ alone.

For each $j$, remove the null set in $B_{\gamma 2^{-j}}(0)$ where the bound in \eqref{eq:dyad} fails. Their countable union is null. Fix $0<|p|<\gamma/16$ outside this union. Put $\omega=p/|p|$ and choose $J\ge0$ so that $\gamma/32<2^J|p|\le\gamma/16$. Then $|B(p)-F_J(p)|\le C_{38}2^{-kJ}\le C_{45}|p|^k$. For $0\le t\le|p|$, the circle $|z-t|=\gamma/2$ lies in $|z|<\gamma$, so Cauchy's estimate bounds $|\frac{\mathrm d^k}{\mathrm dt^k}F_0(t\omega)|$ by $C_{39}k!(2/\gamma)^k$. For $j<J$, $2^jt\le\gamma/16$, so \eqref{eq:dyadder} applies with $\ell=k$. Taylor's formula for $F_J=F_0+\sum_{j<J}D_j$ now bounds $|F_J(p)-\sum_{\ell<k}[F_J]_\ell(p)|$ by
\[
 C_{46}|p|^k\left(1+\sum_{j=0}^{J-1}(1+j)^k\right)
 \le C_{47}|p|^k(1+J)^{k+1}.
\]
For $\ell<k$, $P_\ell(p)-[F_J]_\ell(p)=|p|^\ell\sum_{j\ge J}[D_j]_\ell(\omega)$. Put $j=J+i$. Since $1+j\le(1+J)(1+i)$ and $\sum_{i\ge0}2^{-(k-\ell)i}(1+i)^\ell<\infty$, \eqref{eq:dyadder} at $t=0$ and $2^{-J}<32|p|/\gamma$ give
\[
 \sum_{\ell=0}^{k-1}\sum_{j\ge J}|[D_j]_\ell(p)|
 \le C_{48}\sum_{\ell=0}^{k-1}|p|^\ell 2^{-(k-\ell)J}(1+J)^\ell
 \le C_{49}|p|^k(1+J)^{k-1}.
\]
Adding the bounds for $B(p)-F_J(p)$, the Taylor remainder of $F_J$ and $\sum_{\ell<k}([F_J]_\ell(p)-P_\ell(p))$ gives $|B(p)-\sum_{\ell<k}P_\ell(p)|\le |p|^k(C_{45}+C_{47}(1+J)^{k+1}+C_{49}(1+J)^{k-1})$. Since $1+J\le\log_2(2/|p|)$, we obtain \eqref{eq:point}.
\end{proof}

For $p\in\rd$ and $1\le\ell<2d$ write $A_{\ell+1}[p^{\otimes\ell}]=A_{\ell+1}[p,\ldots,p]$, with $\ell$ copies of $p$. Set $A_1[p^{\otimes0}]=A_1$.
\begin{proposition}\label{prop:tensor}
There are real tensors $A_1,\ldots,A_{2d}$ as in \eqref{eq:tensor}, determined by the law of $a$, and a number $c_7\in(0,1)$ such that $\lambda I\le A_1=A_1^t\le I$ and
\begin{equation}
 \left|\cB(p)-\sum_{\ell=0}^{2d-1}\ii^\ell A_{\ell+1}[p^{\otimes\ell}]\right|
 \le C_{50}|p|^{2d}\logp(2/|p|)
 \quad\text{for a.e. }0<|p|<c_7 .
 \label{eq:taylor}
\end{equation}
\end{proposition}
\begin{proof}
Fix $j\in\mathbb N_0$ and put $L=2^j$. Denote $T,\cC,\wt\cC$ at scale $L$ by $T_L,\cC_L,\wt\cC_L$. By \eqref{eq:Tformula}, $T_L(p)=T_1(Lp)=L^2(p\otimes p)\sum_{\nu=1}^{2m}(1+L^2|p|^2)^{-\nu}$ for real $p$. Thus $T_L(p)$ is smooth at zero. Along each line its holomorphic extension is
\[
 T_L(z\omega/L)= z^2\,\omega\otimes\omega
 \sum_{\nu=1}^{2m}(1+z^2)^{-\nu}
 \quad\text{for }|z|<1,\quad \omega\in S^{d-1},
\]
where $z\in\C$. We have $|1+z^2|\ge15/16$ for $|z|\le1/4$. Choose $0<\gamma<\min\{1/4,c_3\}$ with $C_{14}\gamma^2\sum_{\nu=1}^{2m}(16/15)^\nu\le1/2$. By Lemma~\ref{lem:analytic}, $|\wt\cC_L(z\omega/L)|\le C_{14}$, so $|\wt\cC_L(z\omega/L)T_L(z\omega/L)|\le1/2$ for $|z|<\gamma$, uniformly in $j,\omega$. Define
\begin{equation}
 F_j(p)=I-\big(I+\wt\cC_L(p)T_L(p)\big)^{-1}\wt\cC_L(p)
 \quad\text{for }|p|<\gamma/L .
 \label{eq:Fj}
\end{equation}
By Lemma~\ref{lem:analytic} and $|\wt\cC_L T_L|\le1/2$, $F_j$ is smooth on $B_{\gamma/L}(0)$. At $p=z\omega/L$, $|z|<\gamma$, the Neumann series $\sum_{n\ge0}(-\wt\cC_L T_L)^n$ converges uniformly to $(I+\wt\cC_L T_L)^{-1}$, of norm at most $2$. Thus $z\mapsto F_j(2^{-j}z\omega)$ is holomorphic and bounded by $1+2C_{14}$ there. For $p\in B_{\gamma/L}(0)$, \eqref{eq:Fj} gives $(I+\wt\cC_L T_L)(I-F_j)=\wt\cC_L$. Since $F_j-\cB=\cA-(I-F_j)$ and $\cA=\cC_L(I-T_L\cA)$ by \eqref{eq:square}, we get
\[
 (I+\wt\cC_L T_L)(F_j-\cB)
 =(\cC_L-\wt\cC_L)(I-T_L\cA)\quad\text{for a.e. }|p|<\gamma/L .
\]
By Lemma~\ref{lem:mean}, $0\le\cA=I-\cB\le qI$. Since $\norm{T_L}_{\op}\le1$ by \eqref{eq:split}, $|I-T_L\cA|\le1+q$ a.e. Using $|(I+\wt\cC_LT_L)^{-1}|\le2$ and Proposition~\ref{prop:low} on $|p|<\gamma/L<1/L$, we obtain
\[
 \esssup_{|p|<\gamma 2^{-j}}|F_j(p)-\cB(p)|
 \le 2(1+q)C_{37}2^{-2dj}\quad\text{for }j\ge0 .
\]
This proves \eqref{eq:dyad} with $B=\cB$, $k=2d$ and $C_{38}=2(1+q)C_{37}$. The holomorphic extensions satisfy the uniform bound $C_{39}=1+2C_{14}$. Lemma~\ref{lem:sum} therefore gives $P_0,\ldots,P_{2d-1}$ satisfying \eqref{eq:point} for a.e. $0<|p|<c_7=\gamma/16$.

Let $D_*$ be the difference of two polynomials of degree at most $2d-1$ satisfying \eqref{eq:point} for $\cB$. For some $r_*>0$ and a.e. $0<|p|<r_*$, $|D_*(p)|\le2C_{40}|p|^{2d}\logp(2/|p|)$ after enlarging $C_{40}$ if necessary. By continuity the bound holds for every $0<|p|<r_*$. If $[D_*]_i$ is the first nonzero term, choose $\omega\in S^{d-1}$ with $[D_*]_i(\omega)\ne0$. Then $t^{-i}D_*(t\omega)\to[D_*]_i(\omega)$ as $t\downarrow0$, but the bound forces this limit to vanish since $i<2d$. Thus $D_*=0$.

Since $K(p)$ is real and even, $K$ preserves real fields, as do $P,Q,b$. Thus $\cB$ preserves real fields by \eqref{eq:eff}, so $\cB(-p)=\overline{\cB(p)}$ a.e., and $\cB(p)^*=\cB(p)$ a.e. by Lemma~\ref{lem:mean}. Taking adjoints in \eqref{eq:point} or conjugating at $-p$ yields \eqref{eq:point} with $P_\ell(p)^*$ or $\overline{P_\ell(-p)}$, respectively. Uniqueness in each degree gives $P_\ell(p)^*=P_\ell(p)$ and $\overline{P_\ell(p)}=(-1)^\ell P_\ell(p)$ for real $p$. Thus $\ii^{-\ell}P_\ell$ has real coefficients.\par Set $A_1=P_0$. For $1\le\ell<2d$, polarization gives a unique symmetric $\ell$-linear map $A_{\ell+1}:(\rd)^\ell\to\R^{d\times d}$ with $A_{\ell+1}[p^{\otimes\ell}]=\ii^{-\ell}P_\ell(p)$, proving \eqref{eq:taylor}. By Plancherel, the operator bounds of Lemma~\ref{lem:mean} give $\lambda I\le\cB(p)\le I$ almost everywhere. Indeed, one can test on Fourier transforms $\one_Ev$ for bounded measurable $E$ and a countable dense set of vectors $v\in\C^d$. Along the full-measure set where these bounds and \eqref{eq:point} hold near zero, $\cB(p)\to A_1$ as $p\to0$. Hence $\lambda I\le A_1=A_1^t\le I$. By \eqref{eq:eff}, the law of $a$ determines $\cB$ and hence, by uniqueness and polarization, all $A_{\ell+1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
We deduce \eqref{eq:main} from \eqref{eq:taylor} following \cite[proof of Proposition~2.1, Step~1]{DGL}. Put $k=2d$ and $P_j(p)=\ii^j A_{j+1}[p^{\otimes j}]$ for $0\le j<k$ with the tensors of Proposition~\ref{prop:tensor}. For $u_\eps$ solving \eqref{eq:pde} and $v_n$ solving \eqref{eq:hierarchy}, write $g_\eps^{\mathrm{av}}=\widehat{\E\nabla u_\eps}$ and $g_n=\widehat{\nabla v_n}$. The fluxes $A_1\nabla v_1+f$ and $A_1\nabla v_n+\sum_{j=2}^n A_j\nabla^{j-1}\nabla v_{n+1-j}$ for $2\le n\le k$ are divergence-free $L^2$ fields, hence lie in $\ker K$. By \eqref{eq:tensor}, Fourier transformation gives for a.e. $p\ne0$
\begin{equation}
 \begin{aligned}
 K(p)A_1g_1(p)&=-K(p)\widehat f(p),\\
 K(p)A_1g_n(p)&=-K(p)\sum_{j=1}^{n-1}P_j(p)g_{n-j}(p)
 &&\text{for }2\le n\le k .
 \end{aligned}
 \label{eq:recursive}
\end{equation}
As $K\nabla v_n=\nabla v_n$ and $KP\nabla u_\eps=P\nabla u_\eps$, $g_n(p),g_\eps^{\mathrm{av}}(p)\in\Ran K(p)$ for a.e. $p\ne0$. On $\Ran K(p)$, $K(p)A_1$ acts by $n(p)^tA_1n(p)\ge\lambda$. By the proof of Proposition~\ref{prop:tensor}, $P_j(p)^*=P_j(p)$ and $\overline{P_j(p)}=(-1)^jP_j(p)$, so $P_j(p)^t=(-1)^jP_j(p)$. For odd $j<n$, skew-symmetry gives $p^tP_j(p)p=0$, so $K(p)P_j(p)K(p)=0$ and $K(p)P_j(p)g_{n-j}(p)=0$. Thus \eqref{eq:recursive} gives $g_2=0$. For even $n>2$, each remaining term contains $g_{n-j}$ with $n-j$ even and smaller than $n$. Induction gives $g_{2j}=0$, hence $\nabla v_{2j}=0$ for $1\le j\le d$.

By \eqref{eq:recursive}, $|g_1(p)|\le\lambda^{-1}|\widehat f(p)|$. On $\Ran K(p)$ we invert $K(p)A_1$ and use $P_j(p)=|p|^jP_j(p/|p|)$ to get
\[
 |g_n(p)|\le\lambda^{-1}\sum_{j=1}^{n-1}
 |p|^j \max_{|\omega|=1}|P_j(\omega)|\,|g_{n-j}(p)|
 \quad\text{for }2\le n\le k,\quad\text{a.e. }p\ne0 .
\]
By the proof of Lemma~\ref{lem:sum}, $\max_{|\omega|=1}|P_j(\omega)|$ is bounded in terms of $d,k,\gamma,C_{38},C_{39}$ for $j<k$. Since $|p|^j|p|^{n-j-1}=|p|^{n-1}$, induction on $n$ yields
\begin{equation}
 |g_n(p)|\le C_{51}|p|^{n-1}|\widehat f(p)|
 \quad\text{for }1\le n\le k,\quad\text{a.e. }p\ne0 .
 \label{eq:gn}
\end{equation}

Since $|g_{j+1}(p)|\le C_{51}|p|^j|\widehat f(p)|$, we truncate the expansion of $\cB(\eps p)$ at degree $k-1-j$ in the term containing $\eps^j g_{j+1}(p)$. For $0\le j<k$ and $z\in\rd$ set $E_j(z)=\cB(z)-\sum_{\ell=0}^{k-1-j}P_\ell(z)$. By \eqref{eq:taylor} and the bound $|\cB(z)|\le1$ of Lemma~\ref{lem:mean}, we have for a.e. $z\ne0$
\begin{equation}
 |E_j(z)|\le C_{52}|z|^{k-j}
 \begin{cases}
 \log^{k+1}(2/|z|)&\text{for } |z|<c_7,\\
 1&\text{for }|z|\ge c_7 .
 \end{cases}
 \label{eq:Ej}
\end{equation}
Indeed, for $0<|z|<c_7$, $E_j(z)=E_0(z)+\sum_{\ell=k-j}^{k-1}P_\ell(z)$. By \eqref{eq:taylor}, $|E_0(z)|\le C_{50}|z|^k\log^{k+1}(2/|z|)$ a.e. As $c_7=\gamma/16$, $\log(2/|z|)>1$ and $|z|^\ell\le|z|^{k-j}$ for $\ell\ge k-j$. For $|z|\ge c_7$ use $|z|^\ell\le c_7^{\ell-(k-j)}|z|^{k-j}$ for $0\le\ell<k-j$, taking $\ell=0$ for $\cB$.

Fix $0<\eps\le1$. Since dilations preserve null sets, \eqref{eq:Ej} holds at $z=\eps p$ for a.e. $p$ and all $0\le j<k$. Set $g^{[k]}_\eps=\sum_{j=0}^{k-1}\eps^j g_{j+1}$.\par In the $j$th summand of $K(p)\cB(\eps p)g^{[k]}_\eps(p)$ use homogeneity to write $\cB(\eps p)=\sum_{\ell=0}^{k-1-j}\eps^\ell P_\ell(p)+E_j(\eps p)$. For $1\le r<k$, collecting terms with $j+\ell=r$ gives
\[
 K(p)\sum_{\ell=0}^r P_\ell(p)g_{r+1-\ell}(p)=0
 \quad\text{for a.e. }p\ne0
\]
by \eqref{eq:recursive} with $n=r+1$. The constant term satisfies $K(p)A_1g_1(p)=-K(p)\widehat f(p)=K(p)\cB(\eps p)g_\eps^{\mathrm{av}}(p)$ by \eqref{eq:mean}. Subtracting this term yields
\[
 K(p)\cB(\eps p)(g^{[k]}_\eps-g_\eps^{\mathrm{av}})(p)
 =K(p)\sum_{j=0}^{k-1}\eps^j E_j(\eps p)g_{j+1}(p)
 \quad\text{for a.e. }p\ne0 .
\]
By Lemma~\ref{lem:mean}, $K(p)\cB(\eps p)$ acts on $\Ran K(p)$ by the scalar $n(p)^t\cB(\eps p)n(p)\ge\lambda$ a.e. Since $\eps^j(\eps|p|)^{k-j}|p|^j=(\eps|p|)^k$, \eqref{eq:gn} and \eqref{eq:Ej} give $|\eps^jE_j(\eps p)g_{j+1}(p)|\le C_{53}(\eps|p|)^k|\widehat f(p)|$ for $\eps|p|\ge c_7$. For $0<\eps|p|<c_7$, the bound on each summand is $C_{53}(\eps|p|)^k\log^{k+1}(2/(\eps|p|))|\widehat f(p)|$. For $1\le|p|<c_7/\eps$, $\log(2/(\eps|p|))\le\log(2/\eps)$. For $0<|p|<\min\{1,c_7/\eps\}$ set $t=|p|$ in
\[
 t^k\log^{k+1}\!\frac{2}{\eps t}
 \le 2^k\left(\log^{k+1}\!\frac{2}{\eps}
       +t^k|\log t|^{k+1}\right)
 \quad\text{for }0<t<1 .
\]
Since $\sup_{0<t<1}t^k|\log t|^{k+1}<\infty$ and $\log(2/\eps)\ge\log 2$, $t^k\log^{k+1}(2/(\eps t))$ is bounded by a constant times $\log^{k+1}(2/\eps)$. In all three ranges we use $\max\{1,|p|^k\}\le(1+|p|^2)^{k/2}$. As $(g^{[k]}_\eps-g_\eps^{\mathrm{av}})(p)\in\Ran K(p)$, summing over $0\le j<k$ and dividing by $n(p)^t\cB(\eps p)n(p)\ge\lambda$ yields
\[
 |(g^{[k]}_\eps-g_\eps^{\mathrm{av}})(p)|
 \le C_{54}\eps^k\log^{k+1}(2/\eps)(1+|p|^2)^{k/2}|\widehat f(p)|
 \quad\text{for a.e. }p\in\rd .
\]
Taking the $L^2$ norm in $p$ and applying Plancherel's theorem with $k=2d$ gives \eqref{eq:main}. For $0<\eta<1$, the bound of order $\eps^{2d-\eta}$ follows from $\sup_{0<\eps\le1}\eps^\eta\log^{k+1}(2/\eps)<\infty$.
\end{proof}

\end{document}